\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=16pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17354A}
\definecolor{teal}{HTML}{006D67}
\definecolor{rust}{HTML}{A64220}
\definecolor{muted}{HTML}{415D6A}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdftitle={Brownian switching in split Langevin dynamics},
pdfauthor={Michael J Reale and ChatGPT Astra}}
\newtheoremstyle{result}{7pt}{5pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\textbf{\color{teal}#1}\enspace}
\begin{document}
\pdfbookmark[1]{Abstract}{opening}
{\sffamily\small\bfseries\color{rust} MOLECULAR DYNAMICS \quad / \quad STATISTICAL MECHANICS}\par
\vspace{6pt}
{\fontsize{26}{29}\selectfont\bfseries\color{ink}Brownian switching in split\\Langevin dynamics\par}
\vspace{5pt}
{\large\color{muted}When can a position record tell us it is long enough?\par}
\vspace{7pt}
{\large Michael J Reale, Ph.D.\textsuperscript{1} \quad and \quad ChatGPT Astra}\par
{\small\color{muted}\textsuperscript{1}Graviterra \qquad 22 December 2026 \qquad Companion preprint, revision 2}\par
\medskip
\topic{Abstract.}
How many positions must a molecular dynamics simulation retain to preserve its information about the launch velocity? Consider split Langevin dynamics with known initial position, revealed drift lengths and independent Gaussian displacements of amplitude proportional to $\epsilon$. Under a symmetric variance calibration, exchanging the drift lengths at each step gives an exact product identity for the two shifted Fisher information values. It certifies a lower bound on the fraction retained for every continuation of a prefix.

For bounded independent identically distributed log drift ratios of mean zero and variance $v>0$, put $L=\log(1/\epsilon)$. In hindsight the expected length needed to capture any fixed fraction $\beta\in(0,1)$ of the eventual information is asymptotic to $L^2/(3v)$. A rule that sees the schedule only as it unfolds and succeeds with probability tending to one needs at least $L^2/(2v)$ frames to leading order in expectation. The certificate attains this bound. In the Brownian limit, squared switch ranges predict one third of the variation in certification time and five sevenths of the variation in the earlier of the two retrospective times.

The response to reducing the noise changes when the growing endpoint of a Brownian range switches. Each switch approaches a logistic profile of the narrowest possible width. Under common Gaussian draws, successive intervals have independent limiting standardized velocity errors. In the limit, zero crossings of these errors retain each switch independently with probability $1/2$. An exact precision curve can reveal step parameters that disappear from the limiting curve. With a small timing bias we calculate the Fisher information in the complete limiting curve and quantify the effect of finite reporting precision.

\medskip
{\color{teal}\hrule}
\smallskip
\topic{Reading guide.}
Sections~\ref{sec:model}--\ref{sec:depth} treat trajectory length. Section~\ref{sec:microscopic} resolves individual switches. Sections~\ref{sec:inverse} and~\ref{sec:bias} ask what can be inferred about the schedule itself.
\medskip

{\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Question & Result & Page\\
\midrule
What does exchanging the drifts preserve? & Theorem~\ref{thm:mirror} & \pageref{thm:mirror}\\
What is the cost of deciding in real time? & Theorem~\ref{thm:depth} & \pageref{thm:depth}\\
How narrow can a switch be? & Theorem~\ref{thm:micro-switch} & \pageref{thm:micro-switch}\\
When does the estimated velocity cross the truth? & Theorem~\ref{thm:micro-score} & \pageref{thm:micro-score}\\
How many exact readings identify the clock? & Theorem~\ref{thm:clock-count} & \pageref{thm:clock-count}\\
What survives the Brownian limit? & Theorem~\ref{thm:bias-info} & \pageref{thm:bias-info}\\
What can switch locations predict? & Theorem~\ref{thm:predict} & \pageref{thm:predict}\\
\bottomrule
\end{tabular*}}
\clearpage
\section{From a molecular record to two scalar costs}
\label{sec:model}
A molecule is prepared at a known position. The initial velocity is unknown. Suppose we receive an unwrapped position after each step, together with the integrator parameters used at that step. We would like to stop saving positions as soon as further frames can add little information. That decision is harder than identifying a sufficient prefix after the simulation.

Our earlier study \cite{launch} showed that, for centered random timing, the information response to lowering an extra noise amplitude changes according to the extrema of a Brownian path. The Brownian range and its decomposition are classical \cite{Imhof,ImhofB,Vallois,TV}. We ask what can be determined at finite length, how the changes take place, and how much of the original schedule can be recovered from the response. We distinguish two experiments throughout. A molecular observation is a random position record conditional on its schedule. An information reading is a property of that conditional law. Only the latter is given in the inverse problems in Sections~\ref{sec:inverse} and~\ref{sec:bias}.

\subsection{Observation model}
Use two positive drift lengths $a_i,b_i$, a fixed velocity multiplier $0<\alpha<1$ and kick scale $\sigma>0$. At step $i=0,1,\ldots$, let
\[
 \begin{aligned}
 w_i&=v_i+f_i(q_i), & u_{i+1}^+&=\alpha w_i+\sigma\xi_i,\\
 q_{i+1}&=q_i+a_iw_i+b_i u_{i+1}^++b_i\sigma\sqrt{e_i}\eta_i,
 &v_{i+1}&=u_{i+1}^++g_i(q_{i+1}).
 \end{aligned}
\]
The two noise sequences are independent standard Gaussian vectors, independent of the schedule. The extra displacement acts in the dynamics, before the last position-dependent kick. All components of $q_1,\ldots,q_N$ are measured exactly. The known Borel increments $f_i,g_i$ may couple the coordinates. There are no other constraints. Equal drifts and half force kicks give the BAOAB ordering \cite{LM}. The changes of timing and extra displacement define a family of observation experiments without a claim of sampling accuracy.

Write $r_i=a_i/b_i$. Put $k_0=f_0(q_0)$ and $k_{i+1}=\alpha k_i+g_i(q_{i+1})+f_{i+1}(q_{i+1})$. Subtracting the known kicks is an invertible triangular transformation of the record. In a single coordinate the resulting data are
\begin{equation}\label{eq:adjust}
 Y_i=\frac{(q_{i+1}-q_i)/b_i-(r_i+\alpha)k_i}{\sigma}
     =r_i u_i+u_{i+1}+\sqrt{e_i}\eta_i,\quad
 u_i=\frac{w_i-k_i}{\sigma},\quad u_{i+1}=\alpha u_i+\xi_i .
\end{equation}
Indeed, each $q_{i+1}$ is recovered before $k_{i+1}$ is needed. The parameter is $u_0=v_0/\sigma$. The same calculation in every coordinate gives independent Gaussian experiments after transformation. In particular this reduction applies to an internal Cartesian velocity when all positions and forces are available, even if the particle interactions are nonlinear.

\subsection{Information in a prefix}
Write $J_N$ for the Fisher information about $u_0$. Observing $N$ positions is equivalent for this parameter to one normal observation of variance $1/J_N$ and mean $u_0$ by whitening and projection. Given a tail information $x$, the least squared innovation change needed to match the records for a unit incoming velocity gap is
\begin{equation}\label{eq:step}
 T_{r,e}(x)=\min_y\left((y-\alpha)^2+\frac{(y+r)^2}{e}+xy^2\right)
 =\frac{(r+\alpha)^2+(r^2+e\alpha^2)x}{1+e+ex}.
\end{equation}
The first two terms pay for the two noises and $y$ is the next gap. The minimizer is $(e\alpha-r)/(1+e+ex)$. For a full row rank noise matrix $M$ and mean gap $m$, the least squared norm solving $Mz=m$ equals $m^\top(MM^\top)^{-1}m$, justifying the cost. Full rank follows from the triangular velocity innovations. Thus $J_N=T_{r_0,e_0}\circ\cdots\circ T_{r_{N-1},e_{N-1}}(0)$. It is nondecreasing in $N$ and is bounded by $\alpha^2+r_0^2/e_0$ for $e_0>0$ by taking the first $y=0$.

We will use two calibrations. In Sections~\ref{sec:mirror}--\ref{sec:depth} the noise has a symmetric variance in position units. Starting with Section~\ref{sec:microscopic}, $e_i=\epsilon^2$ is constant in the units of \eqref{eq:adjust}. The two choices differ at finite noise. Bounded ratios bounded away from zero make their variance multipliers uniformly comparable.

\section{An exact identity under exchange of the drifts}
\label{sec:mirror}
Form a second, hypothetical schedule by interchanging $a_i$ and $b_i$ at each step in the original order. Use
\[
 d=\frac{1-\alpha^2}{2},\quad
 H(r)=\frac{(1+\alpha^2)(1+r^2)}{2}+2\alpha r,\qquad
 t=\epsilon^2>0,\qquad e_i=tH(r_i).
\]
The displacement has variance $\sigma^2t\,b_i^2 H(r_i)$ in position units. The identity
\[
 b_i^2H(r_i)=\tfrac14\big[(1+\alpha)^2(a_i+b_i)^2+
                             (1-\alpha)^2(a_i-b_i)^2\big]
\]
shows that exchanging the drifts leaves this physical variance unchanged. Its normalized value becomes $e_i/r_i^2$. Let $J_n,\bar J_n$ denote the two information values and set $K=t^{-1}+d^2$.

\begin{theorem}[Exchange identity]\label{thm:mirror}
For every deterministic schedule of positive finite ratios, with $q=\max(\alpha^2,(1+t/2)^{-1})<1$,
\[
 0\le K-(J_n+d)(\bar J_n+d)\le t^{-1} q^n .
\]
Consequently
\begin{equation}\label{eq:prod}
 \boxed{\qquad (J_\infty+d)(\bar J_\infty+d)=t^{-1}+d^2 .\qquad}
\end{equation}
\end{theorem}

\begin{proof}
For $G(x,y)=K-(x+d)(y+d)$ direct expansion gives
\begin{equation}\label{eq:gap}
 G(T_{r,e}(x),T_{1/r,e/r^2}(y))
 =\frac{(r-\alpha e)^2\,G(x,y)}
 {(1+e+ex)(r^2+e+ey)} .
\end{equation}
Here the calibration enters through $e/t=H(r)$. For $x,y\ge0$ the factor is at most $q$, since $(r-\alpha e)^2\le r^2+\alpha^2e^2$ and $q(1+e)\ge1$. Start from $G(0,0)=t^{-1}$ and iterate backwards. Both limits exist by monotonicity and boundedness. The denominators in the two updates are positive and the derivative numerator is the square $(r-\alpha e)^2$, so extending a prefix cannot lower its value. Since $d>0$, the product bound itself bounds each factor by $K/d$. Let $n\to\infty$ to obtain \eqref{eq:prod}.
\end{proof}

\topic{How the calibration arises.}
Seek an invariant curve $(x+d)(y+d)=K$ by asking that the decreasing involution $U(x)=K/(x+d)-d$ intertwine the two updates. Write $p=K-d^2$. With the second update matrix multiplied by $r^2$, the matrix identity is
\[
 \begin{pmatrix}-d&p\\1&d\end{pmatrix}
 \begin{pmatrix}r^2+e\alpha^2&(r+\alpha)^2\\e&1+e\end{pmatrix}
 =
 \begin{pmatrix}1+e\alpha^2&(1+r\alpha)^2\\e&r^2+e\end{pmatrix}
 \begin{pmatrix}-d&p\\1&d\end{pmatrix}.
\]
Matching lower left entries gives $2d=1-\alpha^2$. The upper left then gives $pe=H(r)$. The remaining entries agree. This explains both the offset and the schedule-dependent noise scale.

\begin{corollary}[Two independent launches with the same unknown velocity]\label{cor:pair}
Use two independent baths with the same parameter and initial position, one for each schedule. The combined infinite experiment dominates two independent midpoint records at the same $\epsilon$. This remains true if both original schedules instead use the smaller physical displacement variance of the midpoint with the same step durations.
\end{corollary}
\begin{proof}
At the midpoint the two factors coincide, giving $J_{\rm mid}=\sqrt K-d$. The arithmetic--geometric mean inequality gives $J_\infty+\bar J_\infty\ge2J_{\rm mid}$. Independent Gaussian precisions add. Extra Gaussian noise simulates the less precise observation. The midpoint variance is the minimum in the symmetric formula above. After transformation \eqref{eq:adjust}, adding the difference in variances simulates the prescribed calibration from the smaller one. This also holds for full sequences by consistency of the coordinatewise construction. For the infinite Gaussian reduction, the finite scores are a bounded-in-$L^2$ martingale under zero launch, converging to a normal score of variance $J_\infty$. Their exponential likelihoods are uniformly integrable by their bounded second moments for each fixed parameter. Thus the limit score is sufficient, with a conditional reconstruction kernel on the standard Borel record space.
\end{proof}

\subsection{A certificate that needs no second trajectory}
Compute $\bar J_n$ from the schedule alone. For every continuation of the current prefix,
\begin{equation}\label{eq:certificate}
 J_n\le J_\infty\le U_n=\frac{K}{\bar J_n+d}-d,\qquad
 C_n=\frac{J_n}{U_n}\le \frac{J_n}{J_\infty}.
\end{equation}
Only two products of $2\times2$ matrices need to be carried forward. The test $C_n\ge0.9$ guarantees at least $90\%$ of the unshifted information. It requires no samples from the exchanged protocol.

For small noise the geometric bound of Theorem~\ref{thm:mirror} can be very loose. A sharper estimate comes from the running range of
\[
 S_j=\sum_{i=0}^{j-1}\log r_i,\quad S_0=0,\quad
 M_n=\max_{0\le j\le n}S_j,\quad m_n=\min_{0\le j\le n}S_j,\quad R_n=M_n-m_n.
\]
Set $g_n=tG(J_n,\bar J_n)$ and note that $g_n$ decreases with $n$.
\begin{lemma}[Range bound]\label{lem:range}
For $n\ge1$, if $\alpha e_i/r_i\le2$ through the prefix, then
\begin{equation}\label{eq:range}
 g_n\le (1+\tfrac12 t\exp(2R_n))^{-1},\qquad
 1-g_n\le(4n+1)^2t\exp(2R_n).
\end{equation}
The second bound holds without the ratio condition.
\end{lemma}
\begin{proof}
Let $D_n$ be the lower right entry of the chronological product of the first update matrices in the intertwining identity. Use the unscaled swapped matrices, with parameters $1/r_i,e_i/r_i^2$, for $\bar D_n$. Iterating \eqref{eq:gap} telescopes the denominators to give
\[
 g_n=\frac{\prod_{i<n}(1-\alpha e_i/r_i)^2}{D_n\bar D_n}.
\]
The numerator is at most one. Each lower right entry is at least one. For $j<k\le n$ a path in the product for $D_n$ goes from row two to column one at $j$, stays in the first coordinate, and returns at $k-1$. When $k\ge j+2$ it contributes at least
$e_j\prod_{i=j+1}^{k-1}r_i^2\ge(t/2)\exp(2(S_k-S_j))$.
The path remaining in the second coordinate gives the initial one and also suffices for adjacent indices since $1+e_j\ge1+tr_j^2/2$. Apply this to the larger excursion in the original or exchanged schedule. For the other bound, choosing the successive gaps $(-1)^i\exp(S_i)$ makes the displacement cost zero, so $J_n\le4n\exp(2M_n)$ and $\bar J_n\le4n\exp(-2m_n)$. Substitute into $1-g_n=t(J_n\bar J_n+d(J_n+\bar J_n))$.
\end{proof}

\section{When is the record long enough?}
\label{sec:depth}
Fix a fraction $0<\beta<1$, put $\epsilon=\exp(-L)$ and let $L$ tend to infinity. Keep the calibration of Theorem~\ref{thm:mirror}. The schedule is now drawn independently of both baths. Let the log ratios be bounded iid with mean zero and variance $v>0$. Compare two lengths,
\[
 H_L^\beta=\min\{n:J_n\ge\beta J_\infty\},\qquad
 T_L^\beta=\min\{n:C_n\ge\beta\}.
\]
The first may use the entire realized schedule in hindsight. The second uses only the first $n$ steps at time $n$. Both ask how much information the prescribed fixed-schedule prefix contains. They assign no extra information to the act of stopping.

For standard Brownian motion $B$ let $\tau$ be the first time its range reaches one, and $\xi$ the time of the maximum through $\tau$. Use $I=1$ when the upper endpoint expands at $\tau$ and $I=0$ otherwise. The maximum time is almost surely unique. At upper attainment the maximum is new, and at lower attainment any tie would contradict uniqueness on some deterministic rational horizon strictly between the tie and $\tau$.

\begin{theorem}[Cost of deciding as the schedule unfolds]\label{thm:depth}
Jointly for any finite selection of fixed fractions,
\[
 \frac{v}{L^2}(H_L^\beta,T_L^\beta)\Longrightarrow(\xi,\tau),
 \qquad
 \frac{v}{L^2}(\E H_L^\beta,\E T_L^\beta)\longrightarrow(1/3,1/2).
\]
For every sequence of stopping times $V_L$ with
$\Prob(J_{V_L}\ge\beta J_\infty)\to1$,
\[
 \liminf_{L\to\infty}\frac{v}{L^2}\E V_L\ \ge\ \frac12 .
\]
The filtration reveals each ratio when used and may include independent randomization and bath draws through that step. At every step the entire sequence of future ratios must be independent of all information revealed so far.
\end{theorem}

\topic{Two kinds of saturation.}
At fixed scaled time $u>0$, $n=\lfloor uL^2/v\rfloor$, the proof gives the joint limit
\begin{equation}\label{eq:time}
 \left(\frac{J_n}{J_\infty}, C_n,
 \frac{J_n(\epsilon/k)}{J_n(\epsilon)}\right)
 \Longrightarrow
 \left(\mathbf1_{\{\xi<u\}},\mathbf1_{\{\tau<u\}},
 k^{2I\mathbf1_{\{\tau<u\}}}\right),\quad k>1 .
\end{equation}
Thus the high gain occurs in a fraction $\Prob(\tau<u)/2$ of schedules in the limit. For half the paths, the informative maximum occurred earlier than the time at which the prefix can certify sufficiency. The two lengths have the same limit on the other half.

\begin{proof}
Use the functional central limit theorem and a Skorokhod coupling to make the interpolated $S_j/L$ at times $jv/L^2$ converge locally uniformly almost surely to $B$. Write $M(u),m(u)$ for its extrema through $u$. For fixed $u$ the range is almost surely different from one, by the continuous distribution of the Brownian range \cite{Imhof}. The condition on $\alpha e_i/r_i$ in Lemma~\ref{lem:range} holds uniformly for large $L$ by bounded log ratios. Since $J_n$ is bounded below by the first reading uniformly for $n\ge1$ and large $L$, the identity
\[
 C_n=\frac{tJ_n(\bar J_n+d)}{tJ_n(\bar J_n+d)+g_n}
\]
and \eqref{eq:range} give $C_n\to0$ before $\tau$ and $C_n\to1$ after $\tau$. In the latter case $tJ_n(\bar J_n+d)=(1-g_n)J_n(\bar J_n+d)/(J_n\bar J_n+d(J_n+\bar J_n))$ stays bounded away from zero. In particular $J_n/J_\infty\to1$ there.

\topic{Before the full range.}
Let $W_n=\sum_{i<n}(r_i+\alpha)^2\exp(2S_i)$. If $u<\tau$, then
\[
 J_n\sim W_n,\qquad \frac{\log W_n}{2L}\to M(u).
\]
Indeed put the successive gaps in \eqref{eq:step} equal to $(-1)^i\exp(S_i)z_i$ with $z_0=1$. Taking all $z_i=1$ gives $J_n\le W_n$. The displacement terms and Cauchy--Schwarz at the optimizer give
\[
 \max_{j\le n}|z_j-1|^2\le
 J_n\sum_{j=1}^n e_{j-1}\exp(-2S_j)
 \le {\rm const}\, n^2 t\exp(2R_n).
\]
This tends to zero exponentially. The velocity costs alone now give $(1-o(1))W_n$. Bounded log ratios and the dense time grid give the second limit. The same equivalence holds for $\epsilon/k$.

If $u<\xi$, a later time strictly before $\tau$ has a larger running maximum. The preceding estimate at that time forces $J_n/J_\infty\to0$. If $\xi<u<\tau$, the lower endpoint finishes the range. Just after $\tau$ choose $h$ with $B_h<m(\tau)$ and $\max_{[u,h]}B<M(\tau)$, using uniqueness and immediate crossing at the stopping time. At index $j=\lfloor hL^2/v\rfloor$ set $z$ to zero permanently, keeping it at one before then. This bounds $J_\infty$ by $W_n$ plus the intervening velocity costs and $\exp(2S_j)/e_{j-1}$. Both additions are exponentially smaller than $W_n$, since $1+m(\tau)=M(\tau)$. Thus $J_n/J_\infty\to1$ also in this case.

\topic{After the full range.}
When $\tau<u$ and the lower end finishes the range, the same argument from a time in $(\xi,\tau)$ gives a limiting gain of one. When the upper end finishes it, use the lower case on the exchanged schedule, whose walk is $-S$. The swapped information diverges since its maximum at completion is strictly positive, as does the original information by comparison with a prefix before $\tau$. Applying \eqref{eq:prod} at both amplitudes, and the certificate for both prefixes, gives gain $k^2$. This proves \eqref{eq:time}. There is no atom of $\xi$ at a fixed $u$, since Brownian motion almost surely immediately exceeds $B_u$ after $u$ and $\tau$ has no such atom. Intersect the statements at rational $u$ and use monotonicity in length to obtain joint convergence of the two hitting times.

\topic{Legitimacy of the means.}
For some fixed $b$ depending on $\beta$ and the model bounds, $R_n\ge L+b$ implies $C_n\ge\beta$ by the first range bound and the uniform first-step lower bound. Independent blocks of $\lceil L^2/v\rceil$ steps have probability bounded below of exceeding $L+b$ in absolute net displacement, by the central limit theorem. This gives a geometric tail in blocks and uniform integrability of both rescaled times.

\topic{Why no reliable rule is earlier to leading order.}
Fix $0<\eta<1$ and $A>0$. On the event that a proposed rule stops at $n\le A L^2$ with $R_n<(1-\eta)L$, the future walk has conditional probability bounded below of reaching
$M_n+\eta L/4$ before $m_n-\eta L/4$ within $B_0 L^2$ more steps, for a fixed $B_0$. Indeed the centered walk stopped on exit has mean $S_n$ and bounded overshoot, so the upper exit probability is at least $\eta/5$ for large $L$. Stopping its squared displacement minus $v$ times elapsed steps first at bounded times gives expected exit time $O(L^2)$ uniformly. Increase $B_0$ and use Markov's inequality.

On this upper exit the range through the hit is at most $(1-\eta/2)L+O(1)$. The deterministic argument for $J\sim W$ above holds uniformly for these lengths and ranges. The hit makes the new $W$ at least $\exp(2M_n+\eta L/2)$ by the final incoming term, whereas $J_n\le4n\exp(2M_n)$. Thus stopping before this excursion fails the fraction test with conditional probability bounded away from zero. Reliability forces the probability of the proposed early stop to vanish. Comparing with the first range $(1-\eta)L$ truncated at $AL^2$, then taking $A\to\infty$ and $\eta\downarrow0$, proves the lower bound by Brownian scaling and the next calculation.

\topic{The two time laws.}
Let $\lambda>0$, $k=\sqrt{2\lambda}$ and $D_u=M(u)-B_u$. Since $dM$ is supported on $D=0$, It\^o's formula gives a bounded stopped martingale $\exp(-\lambda(u\wedge\tau))\cosh(kD_{u\wedge\tau})$. At $\tau$ the drawdown is zero or one. Reflection makes $I$ fair and independent of $\tau$, giving the classical transform
\[
 f(\lambda)=\E\exp(-\lambda\tau)=\frac{2}{1+\cosh k} .
\]
For $u<\tau$ the probability that the current maximum is final is $D_u$ by the Brownian exit formula in $[M(u)-1,M(u)]$. Reaching the old maximum first leads immediately to an increase. Hence
\[
 \Prob(\xi\le u\mid\mathcal F_u)=D_{u\wedge\tau}+I\mathbf1_{\{\tau\le u\}} .
\]
Taking expectations and using optional stopping gives
$\Prob(\xi\le u)=\E M(u\wedge\tau)+\tfrac12\Prob(\tau\le u)$.
By reflection the first term is half the expected stopped range, equal to
$\tfrac12\int_0^1\Prob(c^2\tau\le u)\,dc$ by scaling. Therefore
\begin{equation}\label{eq:times}
 \E\exp(-\lambda\xi)=\tfrac12 f(\lambda)+
 \tfrac12\int_0^1 f(\lambda c^2)\,dc
 =\tfrac12 f(\lambda)+\frac{\tanh(k/2)}{k}.
\end{equation}
The means are $\E\tau=1/2$ and $\E\xi=1/3$. In particular conditional on lower completion $I=0$, $\xi$ has the law of $V^2\tau'$ for a uniform $V$ on $[0,1]$ independent of a copy $\tau'$ of $\tau$. Its conditional mean is $1/6$, one third of the high-gain mean.
\end{proof}

\begin{corollary}[The two records finish at opposite extrema]\label{cor:opposite}
Let $\bar H_L^\beta$ be the retrospective length for the exchanged schedule. Then
\[
 \frac{v}{L^2}\left(T_L^\beta-\max(H_L^\beta,\bar H_L^\beta)\right)
 \longrightarrow 0 \quad\text{in }L^1 .
\]
The expected earlier and later retrospective lengths in these units tend to $1/6$ and $1/2$ respectively.
\end{corollary}
\begin{proof}
The exchanged walk is precisely $-S$. Apply the same pathwise argument in the same coupling to both records. Their limiting lengths are the times of the maximum and minimum through $\tau$. The later is $\tau$. The earlier has mean $2/3-1/2$. Uniform integrability gives the claims.

There is a direct check of both means. Let $U=B-m$ denote drawup and $D=M-B$ drawdown, both stopped at $\tau$. Apply It\^o's formula to their squares up to $u\wedge\tau$. Each regulator acts only at zero. The stopped squares are bounded, so bounded convergence on the left and monotone convergence on the right give $\E U_\tau^2=\E D_\tau^2=\E\tau$. Their sum at termination is one. Moreover, adding the upper and lower integrated conditional exit identities and subtracting $\Prob(\tau\le u)$ gives the earlier time's distribution function $\E[U_u+D_u]$. By scaling this is the law of $V^2\tau'$ with the independent variables of \eqref{eq:times}. This is a distributional identity, with no assertion of independent factors on the original path.
\end{proof}

This identifies the price of online reliability with the wait for a second extremum. Neither a second physical simulation nor knowledge of the future is needed to issue the certificate.

\clearpage
\subsection{Numerical comparison}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{length.pdf}
\caption{\textbf{How long to record.} Left, empirical mean lengths scaled by $L^2$ with $v=1$. Dotted lines give limiting means. Right, empirical transforms (points) and the limits for $\xi$ and $\tau$ (curves). Here $T$ denotes the indicated scaled length.}
\label{fig:depth}
\end{figure}

We used 4,096 independent schedules of fair $\log r_i=\pm1$, seed 481205 and $\alpha=0.7$, reusing the schedules at each $L$. The forward matrix products produced the following means. Parentheses give Monte Carlo standard errors in the last digits.
\begin{center}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
$L$ & $H_L^{0.5}/L^2$ & $H_L^{0.9}/L^2$ & $T_L^{0.9}/L^2$ & Ratio of 90\% means\\
\midrule
16&0.2974(41)&0.3583(46)&0.5151(45)&1.4375\\
32&0.3116(43)&0.3444(47)&0.5098(46)&1.4805\\
64&0.3183(44)&0.3360(45)&0.5001(45)&1.4883\\
Limit & $1/3$ & $1/3$ & $1/2$ & $1.5$\\
\bottomrule
\end{tabular}
\end{center}
We continued until every computed $C_n$ exceeded $1-10^{-10}$. Taking $J_n$ and $U_n$ in turn as the target total gave identical first passages for both retrospective fractions in every trial. This is a floating-point comparison. The two rules in the table both use unshifted information. The records were generated from the schedule formula, without estimating a covariance from a molecular sample.

\clearpage
\subsection{The same stopping cost at constant relative noise}
The time laws and optimality in Theorem~\ref{thm:depth} also hold for the original $e_i=t$ scheme with a different certificate. More generally take $e_i=t h_i$ with $h_i$ known as each step arrives and bounded above and away from zero. Retain the independence from future ratios. Write
\[
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}=
 \prod_{i=0}^{n-1}\begin{pmatrix}
 r_i^2+\alpha^2 e_i &(r_i+\alpha)^2\\ e_i &1+e_i
 \end{pmatrix}
\]
in chronological order. For $n\ge1$ any nonnegative tail gives an information value between $B/D$ and $A/C$. Thus use $\widetilde C_n=BC/(AD)$ as the certified fraction. It increases with $n$, since the image intervals for possible tails are nested.

For large $L$ the determinant is at most $\exp(2S_n)$. The upper excursion argument of Lemma~\ref{lem:range} yields $D\ge 1+c_0 t\exp(2R_n)$ if the minimum precedes the maximum, for some $c_0>0$ using the bounded ratios. If the maximum comes first at $j$ and the minimum at $k$, take the path in $A$ leaving the first coordinate at $j$ and returning at $k-1$. Relative to $\exp(2S_n)$ its contribution is at least $(r_j+\alpha)^2 e_{k-1}\exp(2(S_j-S_k))$ when $k\ge j+2$. For adjacent indices use $r_j^2+\alpha^2 e_j$ directly. Hence $1-\widetilde C_n=\det/(AD)\le(1+c_0 t\exp(2R_n))^{-1}$ with a possibly smaller constant. Constant prefixes of the walk satisfy the same estimate by a diagonal term.

The pre-range comparison with $W_n$, the trial jump after a lower finish and the reliability lower bound use only the uniform bounds on $h_i$. Thus the first certified length is bounded above by the first range $L+O(1)$ and cannot precede the first range $(1-\eta)L$ by the reliability argument, for every fixed $\eta>0$ on bounded rescaled time intervals, except with vanishing probability. This proves the same joint and mean limits. The exact product \eqref{eq:prod} still requires the specified calibration.

\subsection{Waiting for both certificates}
Return to Theorem~\ref{thm:depth} and let $\bar T_L^\beta$ denote the exchanged certificate time. Waiting for both costs the same to leading order. We can see this directly on the walk. Put $u_j=S_j-m_j$, $d_j=M_j-S_j$ and $Q_j=u_j^2+d_j^2$. For a step $X=S_{j+1}-S_j$ with $|X|\le K$, squaring gives
\[
 Q_{j+1}-Q_j=2(u_j-d_j)X+2X^2-(R_{j+1}-R_j)^2 .
\]
Since $0\le R_{j+1}-R_j\le K$, the squared overshoots sum to at most $K R_W$ through any bounded stopping time $W$. Conditioning each step on the past gives $2v\E W-K\E R_W\le\E Q_W\le2v\E W$.

Let $\rho_r$ be the first time the range reaches $r>0$. Take $W=V_L\wedge n\wedge\rho_r$. At a range extension $Q=R^2$. Since $\Prob(V_L>n)\le\E(V_L\wedge n)/n$, we obtain
\[
 (2v+r^2/n)\E(V_L\wedge n)\ge r^2\big[1-\Prob(V_L\le n,\ R_{V_L}<r)\big].
\]
For a reliable rule, $r=(1-\eta)L$ and $n=\lceil AL^2\rceil$, the probability vanishes by the exit argument above. Send $A$ to infinity and then $\eta$ to zero. The lower bound $1/2$ still holds if the cost is capped at $\lceil L^3\rceil$.

Conversely take $W=n\wedge\rho_r$. Since $Q_W\le R_W^2$ and $R_W\le r+K$, monotone convergence gives $2v\E\rho_r\le(r+K)^2+K(r+K)$. Range $L+b$ suffices for both schedules, so $v\E\max(T_L^\beta,\bar T_L^\beta)/L^2\to1/2$.

\subsection{A discrete proof of the price of hindsight}
The factor $3/2$ between online and retrospective expected lengths
has a direct explanation on the walk. A cubic in the drawdown measures
the number of steps saved by looking into the future. This proof of
the means uses no weak convergence of stopping times.
Set $D_n=M_n-S_n$ and fix $0<\eta<1$. Put $r=(1-\eta)L$,
$N=\lceil L^{5/2}\rceil$, $m=\lceil L^3\rceil$ and
$W=\min(T_L^\beta,\rho_r,N)$.
The probability $p$ that $R_W<r$ tends to zero. Indeed the
early-stop estimate applies to $T_L^\beta$, first up to $AL^2$. The remaining probability is $O(1/A)$ by the certificate mean bound. Let $A$ grow. Also,
$T_L^\beta\ge N$ has probability $O(L^{-1/2})$.
The stopped square estimate gives
$r^2(1-p)\le 2v\E W$.
Together with the online upper bound, this yields
$v\E W/L^2=1/2+O(\eta)+o(1)$.

The potential $F(x)=x^3-rx^2$ vanishes at both possible
drawdowns at an exact range hit. For $X=S_{n+1}-S_n$,
\[
 F(D_{n+1})-F(D_n)
 =(2rD_n-3D_n^2)X+(3D_n-r)X^2+\Delta_n,
\quad |\Delta_n|\le K^3+K(r+K)(M_{n+1}-M_n)
\]
before $W$. At the stopping index,
$\E|F(D_W)|\le K(r+K)^2+r^3p$. Taking expectations therefore gives
\[
 v\bigg|3\E\sum_{n<W}D_n-r\E W\bigg|
 \le K^3\E W+2K(r+K)^2+r^3p.
\]

On $A_n=\{n<W\}$ freeze the old maximum and look forward
starting with step $n$ itself until exit from $[h-L,h)$ or the absolute deadline $m$,
using $h=M_n\pm\eta L$. If $S_n\ge h$, the test exits at once at the top. For the plus sign an upper exit forces
$H_L^\beta>n$. For the minus sign a lower exit forces
$H_L^\beta\le n$. To see the latter, if $k$ is the lower exit,
the whole suffix can add at most
$4(k+1)\exp(2h)$ to $J_n$. Indeed the backward updates have
Lipschitz constants at most $r_i^2$ for large $L$, and the tail can be
cut to zero at $k$ in the variational upper bound, retaining the displacement cost at $k-1$. The prefix already supplies
$\exp(2M_n)$ divided by a polynomial in $m$, since its maximum
occurred strictly before $n$ and its range is below $r$.
For the plus test, the walk before $n$ stays above $h-L$ by the
range bound. Until the upper exit the remaining steps stay in the
band. The upper-exit bound gives at least $\exp(2h)$ divided by a
polynomial in $m$ for the full information, whereas the old prefix
costs at most a polynomial times $\exp(2M_n)$.

The stopped future displacement has mean zero on $A_n$. If either
test is still live at $m$, the entire walk has stayed in $[-2L,2L)$
through $m$. By the stopped square bound that event has probability
$O(1/L)$. After the starting step, overshoots are at most $K$.
An immediate upper exit in the minus test strengthens the lower bound.
The two comparisons give
\[
 \big|L\Prob(A_n,H_L^\beta\le n)-\E[\mathbf1_{A_n}D_n]\big|
 \le (\eta L+K)\Prob(A_n)+O(1)
\]
uniformly in $n<N$. The $O(1)$ term is the product of $L$ and
the probability bound for the unfinished test. Sum over $n$ and
use $\sum_{n<W}\mathbf1_{\{H_L^\beta\le n\}}=(W-H_L^\beta)^+$.
The cubic bound then yields
$v\E(W-H_L^\beta)^+/L^2=1/6+O(\eta)+o(1)$.
Since $0\le H_L^\beta-\min(H_L^\beta,W)\le T_L^\beta-W$,
letting $\eta\downarrow0$ proves the mean $1/3$.
Apply the same calculation to $-S$ and subtract the later mean
$1/2$ from the sum of the two means to obtain $1/6$ for the earlier
record.

\topic{Joint convergence from one-sided bounds.}
Here is an alternative proof using the discrete means. The invariance
principle supplies weak convergence of the interpolated clocks. Along
any deterministic sequence of bounded-increment schedules for which
these clocks converge locally uniformly to a continuous path of
unbounded range, the liminf of each normalized retrospective time
is at least the first time of its maximum through unit range. Indeed,
the peak through any earlier fixed time is smaller by a strictly
positive margin. Test the upper exit at the old peak plus a small
fraction of this margin, in units of $L$. The limiting path reaches
the upper boundary strictly before it can cross the lower boundary.
The same is true of the approximating schedules for large $L$. The
upper exit comparison gives the claimed lower bound.

The certificate also forces retrospective success on the exchanged
schedule at fraction $\beta^2 c/(c+d)$, where $c>0$ is a uniform
lower bound on the first reading and $d$ is the mirror offset.
Indeed write $P,Q$ for the two full information values and $x,y$ for
the corresponding partial ones. The certificate inequality gives
$\beta(P+d)(Q+d)\le (x+\beta d)(y+d)$, hence
$\beta Q\le y+d\le (1+d/c)y$. One of the two first extremum
times equals the unit-range hitting time. Therefore this time is a
lower bound on the liminf of every normalized certificate time.

For a finite vector of these times let $s$ be the sum of its
coordinates. If $z_i$ and $z$ are the corresponding realized vectors
in the preceding sequential comparison, then
$\|z_i-z\|_\infty\le s(z_i)-s(z)+o(1)$.
For any bounded Lipschitz test $g$ with constant $A$, both
$As\pm g$ satisfy the sequential lower bound. Apply the lower
integral inequality for weak convergence to these functions after
adding a constant to make them nonnegative. For each level $t$ take the closure of the union, over indices
$i\ge m$, of the admissible input paths whose test value is at most
$t$. Up to a null set their decreasing intersection lies in the
limiting sublevel set by the sequential bound. Apply the closed-set
inequality for each $m$, let $m$ tend to infinity, then integrate
the complementary tail bounds. The expected costs converge by the discrete mean identities
and the Brownian means. Subtraction gives convergence for $g$,
as required.

\topic{A one-sided proof of the fixed-time law.}
There are no deterministic atoms in either time. For $\tau=u$,
a rational separator $s$ strictly between the two extrema gives
$B_u=M(s)-1$ or $B_u=1+m(s)$. Each equality has probability zero
by the independent diffuse increment after $s$. For $\xi=u<\tau$,
consider the shifted process $B_{u+t}-B_u$. Its maximum up to
each positive rational range is strictly positive almost surely
by the uniform maximum law. Since the process is nonzero at every
positive rational time almost surely, those positive maxima occur
arbitrarily soon, ruling out $\xi=u$.

The lower bounds on the two stopping times force $J_n/J_\infty\to0$
before $\xi$ and $C_n\to0$ before $\tau$ along any converging
sequence as above. After $\tau$ the range has passed one strictly
almost surely, so the certificate tends to one at both amplitudes.
For the gain comparison, use that the step cost decreases with
displacement variance. The calibrated variances lie between two
positive constants times $\exp(-2L)$, at either fixed amplitude
factor. Before unit range both comparison scores are asymptotic to
$W_n$, by bounding the error using a sampled range $p<1$ reached
after $u$. After unit range at lower completion, both infinite
comparison scores are asymptotic to the unit-factor constant-noise
score by the inactive-endpoint gain estimate. At upper completion
apply this argument to the exchanged record and use the exact
infinite mirror product. The positive maximum ensures divergence
of the original information, so its additive offset disappears.
These give the asserted gain limits.

To finish, put $Y=J_n/J_\infty$ and $Y'=\mathbf1_{\{\xi<u\}}$.
For $0<b<1$, threshold inversion gives
$\{Y\ge b\}=\{vH_L^b/L^2\le u\}$. Thus the stopping-time
limit gives $\liminf\E Y\ge b\E Y'$. Conversely, the pathwise
vanishing before $\xi$ gives
$\liminf\E(1-Y)\ge\E(1-Y')$. Letting $b$ increase to one
yields convergence of the expected deficits. Along each converging
sequence the sup norm of the discrepancy of the triples is at most
$(1-Y)-(1-Y')+o(1)$. Indeed the other two coordinates converge,
and either $Y'=1$ or $Y\to0$. Applying the same Lipschitz-test
argument with the deficit as cost proves the triple law.

\clearpage
\section{How fast can the information change?}
\label{sec:microscopic}

On the original noise scale the response is smooth. We show that
each Brownian switch is resolved by a transition at the fastest rate
allowed by \emph{any} schedule. The direction of a transition matters
even at its halfway point. There, halving the noise multiplies
information asymptotically by $5/2$ on a rise and $8/5$ on a fall.

\subsection{A sharp bound for every clock}

Fix $0<\alpha<1$ and positive finite ratios $r_i$. Write
$S_j=\sum_{i=0}^{j-1}\log r_i$ and $S_0=0$. At relative displacement
amplitude $\exp(-s)$ use normalized velocity information
$\mathcal J_N(s)=J_N(\exp(-s))$, $F_N=\tfrac12\log\mathcal J_N$
and $D_N=F_N'$. Thus $D_N$ measures sensitivity to a fractional
reduction of the displacement noise. The adjusted Gaussian
observations are $r_i u_i+u_{i+1}+\exp(-s)\eta_i$ with
$u_{i+1}=\alpha u_i+\xi_i$, parameter $u_0$ and independent
standard normals $\xi_i,\eta_i$. We allow any positive record length
$N$ and also the increasing information limit at $N=\infty$.

\begin{lemma}[Maximum rate of change]\label{lem:micro-speed}
For every clock, $0\le D_N\le1$ and
\[
             -2D_N(1-D_N)\le D_N'\le 2D_N(1-D_N).
\]
In either direction a passage between $d$ and $1-d$, $0<d<1/2$,
requires an interval of length at least $\log((1-d)/d)$ in $s$.
The roots of $D_N=1/2$ are locally finite.
\end{lemma}

\begin{proof}
For finite $N$ diagonalize the covariance at zero displacement
noise. Its eigenvalues $\lambda_j$ are positive by triangularity
of the velocity innovations. Let $w_j$ be the squared components of
the derivative of the mean in this basis. Put $e=\exp(-2s)$. Then
\[
 \mathcal J_N(s)=\sum_j\frac{w_j}{\lambda_j+e},\qquad
 p_j=\frac{e}{\lambda_j+e},\qquad
 \pi_j=\frac{w_j}{(\lambda_j+e)\mathcal J_N(s)} .
\]
The law $\pi$ weights a direction by its share of information.
We have $D_N=\mathbb E_\pi p$, $\pi_j'=2(p_j-D_N)\pi_j$ and
$p_j'=-2p_j(1-p_j)$, so
\begin{equation}\label{eq:micro-speed}
 D_N'= -2D_N(1-D_N)+4\operatorname{Var}_\pi p
     = 2D_N(1-D_N)-4\mathbb E_\pi[p(1-p)] .
\end{equation}
The absolute derivative of $\log(D_N/(1-D_N))$ is thus at most
two wherever $0<D_N<1$, giving the claimed width.

For infinite records use the law $\mu_N$ of $p$ at $s=0$ to write
\[
 \frac{\mathcal J_N(s)}{\mathcal J_N(0)}
    =\int_0^1\frac{d\mu_N(t)}{1-t+et}.
\]
The first-step choice of zero next velocity gap gives
$\mathcal J_N(s)\le\alpha^2+r_0^2/e$. Any subsequential weak limit
of $\mu_N$ on $[0,1]$ gives the same representation at infinity.
The integral is real analytic locally in $e>0$ by geometric expansion.
The identities extend with $p=et/(1-t+et)$ and weights proportional to
$(1-t+et)^{-1}d\mu(t)$. In particular the derivatives of $D_N$ of
every fixed order are bounded uniformly in $s,N$ and the clock by
iterating the differentiation rules for moments of $p\in[0,1]$.

It remains to exclude $D_N\equiv1/2$, immediate for $N=1$.
Otherwise this would give $\mathcal J_N=C/\sqrt e$. With $x$ the
tail information, the one-step minimum at $r=r_0$ gives
\[
 (1+e)\mathcal J_N=(r+\alpha)^2+
 \frac{(r-e\alpha)^2x}{1+e+ex}.
\]
The left side would have its unique minimum at $e=1$, while the right
side is minimized at $r/\alpha$. Hence $r=\alpha$, $C=2\alpha^2$.
Substitution forces $x=2/\sqrt e$ for $e\ne1$ and then by continuity
at $1$. Repeating the argument rules out every finite record, since
it would end with a one-step tail. Even allowing positive stepwise
dampings $\alpha_i$, an infinite record must start with
$(r_0,\alpha_0)=(a,a)$ for some $a>0$ and have
$(r_i,\alpha_i)=(1,1)$ thereafter. Conversely the unit tail has
information $2/\sqrt e$, the unique positive fixed point of the recursion,
giving $2a^2/\sqrt e$ at the start. Common damping below one excludes
this family. Analyticity now implies local finiteness.
\end{proof}

\subsection{The number and shape of transitions}

Assume that the linearly interpolated clock $S_j/L$ at times $jv/L^2$
converges in distribution, locally uniformly, to standard Brownian
motion $B$ for some $v>0$. Let $N/L^2\to\infty$, allowing $N=\infty$.
Use the same realized clock for every $s$. At the first attainment
of range $c>0$ by $B$ write $A(c)$ for its running maximum.
The active endpoint is upper when the slope of $A$ is one and
lower when it is zero. Call a change of endpoint a switch.

\paragraph{Construction and the iid case.}
Here is the route used in the formal proof.
On the rational time axis take walks with independent normal increments
of variance $1/n!$ on the mesh $1/n!$. Record a nonnegative rational
time once its reduced denominator is at most $n$, and put zero at all
other coordinates. Each marginal is then either zero or already has its
limiting law. Compact coordinate sets with summable error budgets give
tightness on the countable product. In any weak subsequential limit,
each rational increment has the required normal law and is independent
of its rational past. Indeed these statements hold eventually on the
grids and pass to the limit by bounded continuous tests.

On a fixed compact interval the fourth moment bound gives probability
$O((2\rho^4)^{-j})$ that some adjacent dyadic increment at mesh
$2^{-j}$ exceeds $\rho^j$, with $\rho=9/10$. The same estimate
controls the error of rounding down any fixed rational time.
Borel--Cantelli and summing the geometric tails give a uniformly
continuous rational path on every compact interval almost surely.
Extend continuously, using the zero path on a measurable null
exception. Approximation of all times from below preserves their
order. Bounded continuous tests on finite past vectors therefore give
independence of each future increment from the natural past.

For centered bounded iid log ratios with variance $v>0$, compare
the linearly interpolated $n$-step walk divided by $\sqrt{nv}$ on
$[0,1]$ with the polygon through its values at steps
$j\lfloor n/m\rfloor$, placed at times $j/m$.
For fixed $m$ the block central limit theorem gives the Brownian
polygon. The fourth moment maximal bound and a union bound over
the blocks give $O(1/(m\eta^4))$ for the limiting upper probability
of a uniform error exceeding $\eta>0$. Let $m$ increase and use
continuity of the Brownian paths. Rescaling on each compact interval
gives the stated clock convergence. In particular the same fair
two-point walk converges to any such Brownian realization in law,
proving uniqueness of the continuous path law.

\begin{theorem}[Profiles at the switches]\label{thm:micro-switch}
Fix $0<a<b<\infty$. The points $s/L\in[a,b]$ at which $D_N(s)=1/2$,
marked by the direction of crossing, converge in law to the switches
of $A$ with those directions. These form a Poisson process of intensity
$dc/c$ with alternating marks and fair first direction. With probability
tending to one all roots in this interval are simple (ties may be marked arbitrarily).
About each root $s_\circ$, with mark $\nu=+1$ for rising and $-1$ for
falling, the profile is
\begin{equation}\label{eq:micro-profile}
 D_N(s_\circ+x)=\frac{1}{1+\exp(-2\nu x)}+o(1).
\end{equation}
The errors, including any fixed number of derivatives in $x$, tend to
zero in probability uniformly over bounded $x$ and all the roots.
For each fixed $0<d<1/2$, with probability tending to one there is
just one passage between $d$ and $1-d$ per root and no other passage.
Their widths are $\log((1-d)/d)+o(1)$ in probability. Jointly,
\begin{equation}\label{eq:micro-count}
 \left(2\int_{aL}^{bL}D_N(1-D_N)\,ds,\
       \int_{aL}^{bL}|D_N'|\,ds\right)
 \ \Longrightarrow\ (K,K),\qquad K\sim\mathrm{Poisson}(\log(b/a)).
\end{equation}
\end{theorem}

In particular the transition between $10\%$ and $90\%$ response spans
an asymptotic factor of nine in displacement amplitude. For a reduction
by $k>1$ starting at the halfway point, integrating
\eqref{eq:micro-profile} gives information ratios
$(1+k^2)/2$ on a rise and $2k^2/(1+k^2)$ on a fall.

\paragraph{What the joint limit records.}
The root count has the discrete topology. List the rescaled roots in
increasing order with their signs, padding the list by $(0,0)$.
Use the product topology on the list and include both integrals
in \eqref{eq:micro-count}. All these coordinates converge jointly
with the height and marginal curves and the fixed probes of the
companion paper \cite{launch}. The count records any extra roots
that could evade detection at the end of a list.

\subsection{The two local costs}

\begin{proof}[Proof of Theorem~\ref{thm:micro-switch}]
Along any sequence $L\to\infty$ couple the interpolated clocks to $B$
with almost sure locally uniform convergence by the Skorokhod
representation theorem. All estimates below hold on a full-probability
set in this coupling. Exponentially small errors are
$O(\exp(-\gamma L))$ with some path-dependent $\gamma>0$ which may
decrease between estimates. No rate of clock convergence is assumed.

\paragraph{Energy estimates.}
Write the normalized velocity gap as $(-1)^i\exp(S_i)z_i$, $z_0=1$.
For finite $N$, $\mathcal J_N(s)$ is the minimum of
\[
 P+Q=\sum_{i=0}^{N-1}\exp(2S_i)(\alpha z_i+r_i z_{i+1})^2
    +\exp(2s)\sum_{j=1}^N\exp(2S_j)(z_j-z_{j-1})^2 .
\]
Indeed the Gaussian squared distance is the minimum squared norm of
an innovation change matching the two means. The two terms are the
velocity and displacement costs. For $k<l$ define
\[
 W_{kl}=\sum_{i=k}^{l-1}(r_i+\alpha)^2\exp(2S_i),\qquad
 R_{kl}=\sum_{j=k+1}^{l}\exp(-2S_j).
\]
Write $P_{kl}$ for the first energy restricted to $k\le i<l$.
For any candidate we have
\begin{align}
 \max_{k\le j\le l}|z_j-z_k|
   &\le \exp(-s)\sqrt{R_{kl}Q},\label{eq:micro-gap}\\
 \left|\sqrt{P_{kl}}-|z_k|\sqrt{W_{kl}}\right|
   &\le \sqrt{W_{kl}}\exp(-s)\sqrt{R_{kl}Q}.
   \label{eq:micro-peak}
\end{align}
The first estimate is Cauchy--Schwarz. The second applies the reverse
triangle inequality to the vector of velocity changes. At the
minimizer, minimizing just step $i<N$ over its next gap gives
\begin{equation}\label{eq:micro-high}
 |z_i|\le
 \frac{\sqrt{1+\exp(-2s)}}{(r_i+\alpha)\exp(S_i)}
 \sqrt{\mathcal J_N(s)} .
\end{equation}
For fixed endpoints $z_k,z_l$ the least displacement cost on the
interval is $\exp(2s)(z_l-z_k)^2/R_{kl}$. Linear interpolation
in $R_{kj}$ attains it, taking $R_{kk}=0$.

A time $u$ used as an index means $\lfloor uL^2/v\rfloor$.
On any fixed interval $[u,w]$ of positive length, including
intervals chosen from the limiting path,
\begin{equation}\label{eq:micro-extrema}
 \frac{\log W_{uw}}{2L}\longrightarrow\max_{[u,w]}B,\qquad
 \frac{\log R_{uw}}{2L}\longrightarrow-\min_{[u,w]}B .
\end{equation}
There are $O(L^2)$ terms, the maximal step of $S$ is $o(L)$ on
bounded time intervals, and the grid becomes dense.

\paragraph{Ordering the extrema.}
Start at the first attainment of range $a/2$. If the upper endpoint
is active, follow the path until its first return to the old minimum.
The maximum attained on this segment sets the next switching range.
Starting at range $c$, the probability of extending it to $d>c$
before that return is $c/d$ by the Brownian exit formula. The return
is a stopping time and Brownian motion immediately moves past the
opposite endpoint. Repeat with endpoints reversed. The strong Markov
property gives independent mean-one exponential spacings in log
range and reflection gives the fair sign. In particular there are
finitely many switches on $[a,b]$ and none at its endpoints almost
surely.

Fix a switch at $c_*=M-m$, with maximum $M$ and minimum $m$.
There are times $0<u<w<h$ satisfying the following separations.
Each pair in the first two columns gives the minimum and maximum
on that interval.
\[
\begin{array}{c|cc|cc}
 & [0,u]&[u,w]& \text{on }[w,h]&B_h\\ \hline
 \text{rise }(0\to1)&(>m,M)&(m,<M)&\min B>m &>M\\
 \text{fall }(1\to0)&(m,<M)&(>m,M)&\max B<M &<m
\end{array}
\]
For a rise, the path is extending its lower endpoint before returning
to the old maximum. Take $u$ at attainment of an intermediate range
strictly between the preceding starting range and $c_*$. Take $w$
after the last minimum on the segment, before the return, and $h$
just after the return where the path has exceeded $M$. Continuity
gives all the strict inequalities. Reflection gives the other row.
In particular we need no immediate crossing at the random time of
first attainment of the switching range.

Choose $P_*,R_*$ according to the order of the extrema.
\[
 \begin{array}{c|cc}
  &P_*&R_*\\ \hline
  \text{rise}&W_{0u}&R_{uw}\\
  \text{fall}&W_{uw}&R_{0u}
 \end{array}
 \qquad
 Q_*=\exp(2s)/R_*,\quad s_*=\tfrac12\log(P_* R_*).
\]
Equation~\eqref{eq:micro-extrema} gives $s_*/L\to c_*$.
We claim that on some fixed neighborhood $|s/L-c_*|<\eta$,
uniformly in finite $N>h$,
\begin{equation}\label{eq:micro-model}
 \mathcal J_N(s)=(1+O(\exp(-\gamma L)))
 \begin{cases}
 P_*+Q_* &\text{on a rise},\\[2pt]
 (P_*^{-1}+Q_*^{-1})^{-1} &\text{on a fall}.
 \end{cases}
\end{equation}
Take $\eta>0$ sufficiently small relative to all strict gaps in the
table. At $s/L=c_*$ both costs have log divided by $2L$ tending to
$M$. Varying $s/L$ by $\eta$ changes the scaled log of $Q_*$ by at
most $\eta$.

\paragraph{Rise.}
Use $z=1$ through $u$, interpolate to zero in resistance on $[u,w]$,
then stay at zero. The cost is at most $P_*+Q_*+W_{uw}$, where
$W_{uw}/P_*$ is exponentially small. At the minimizer
\eqref{eq:micro-peak} yields
\[
 \sqrt{P_*}\le\sqrt P+
 \exp(-s)\sqrt{P_* R_{0u}}\sqrt Q .
\]
The coefficient of $\sqrt Q$ is exponentially small because
$\min_{[0,u]} B>m$. Also \eqref{eq:micro-gap} through $h$ gives
\[
 \sqrt{Q_*}\le
 \sqrt{R_{0h}/R_*}\sqrt Q+\sqrt{Q_*}|z_h|.
\]
The ratio $R_{0h}/R_*$ equals one up to exponentially small error by
the two strict minimum gaps outside $[u,w]$.
By \eqref{eq:micro-high} and $B_h>M$, the last term is at most an
exponentially small multiple of $\sqrt{\mathcal J_N}$.
Taking the Euclidean norm of the two inequalities gives the required
lower bound.

\paragraph{Fall.}
Use a free level $y\in[0,1]$. Interpolate from one to $y$ in
resistance through $u$, keep $y$ until $h-1$, and set $z=0$ from
$h$ onwards. The cost is at most
\[
 P_* y^2+Q_*(1-y)^2+
 W_{0u}+W_{wh}+\exp(2s+2S_h).
\]
The three error terms are exponentially small relative to
$\min(P_*,Q_*)$ by the two maximum gaps and $B_h<m$.
Minimizing the quadratic gives the second expression in
\eqref{eq:micro-model}. Conversely, at the true minimizer,
\begin{align*}
 \sqrt{P_*}|z_u|&\le\sqrt P+
   \exp(-s)\sqrt{P_*R_{uw}}\sqrt Q,\\
 \sqrt{Q_*}|1-z_u|&\le\sqrt Q.
\end{align*}
The coefficient of $\sqrt Q$ in the first line is exponentially
small since $\min_{[u,w]} B>m$. The norm of the left side is at
least the square root of the minimum of the same quadratic, even
when $z_u$ is unrestricted. This proves the claim.

\paragraph{Away from switches.}
For $c$ strictly inside an interval of lower growth choose
$u,h$ at the first attainments of smaller and larger ranges within
that interval. Write $M=A(c)$, $m=M-c$. Then
$\max_{[0,u]}B=M$, $\min_{[0,u]}B>m$,
$\max_{[u,h]}B<M$ and $B_h<m$. Staying at one until $h-1$ then
dropping to zero gives cost at most
$W_{0u}+W_{uh}+\exp(2s+2S_h)$. The last two terms are exponentially
small relative to $W_{0u}$ for $s/L$ near $c$.
Equation~\eqref{eq:micro-peak} through $u$ gives the matching lower
bound. For upper growth the reversed inequalities give
$\min_{[0,u]}B=m$, $\max_{[0,u]}B<M$,
$\min_{[u,h]}B>m$ and $B_h>M$.
Interpolate to zero in resistance through $u$. The cost is at most
$\exp(2s)/R_{0u}+W_{0u}$, and the second term is exponentially small
relative to the first. The bound
$1\le\exp(-s)\sqrt{R_{0h}Q}+|z_h|$ and
\eqref{eq:micro-high} give the reverse bound with the same precision.
These comparisons use the entire open interval between returns, so
they apply to all nonswitch levels there, including random ones.

\paragraph{Excluding extra roots.}
All cost estimates pass to $N=\infty$ by taking limits.
After taking half logarithms the errors remain exponentially small.
On slightly smaller neighborhoods this also holds for each fixed
positive derivative. Indeed the comparison functions have bounded
derivatives of all positive orders, as do the actual $F_N$ by
Lemma~\ref{lem:micro-speed}. For an error bounded by
$O(\exp(-\gamma L))$ with bounded second derivative, use a difference
quotient of step $\exp(-\gamma L/2)$, then iterate for higher
derivatives.

The two half logarithms in \eqref{eq:micro-model} have derivatives
$1/(1+\exp(-2\nu(s-s_*)))$. Take disjoint neighborhoods of the
finitely many switches and a finite cover of the compact remainder
by the nonswitch estimates. Shrink neighborhoods before taking the
cover to leave room for differentiation. Outside the switch
neighborhoods $D_N$ is exponentially close to zero or one and
$D_N'$ is exponentially small. In each switch neighborhood,
$D_N-1/2$ has opposite signs at $s_*-1$ and $s_*+1$ and no zero
farther from $s_*$. Its derivative has strict sign $\nu$ between
these two points and is bounded away from zero in magnitude.
Thus there is exactly one root and
\[
                 s_\circ=s_*+O(\exp(-\gamma L)).
\]
This proves the marked convergence and profile statement.
For fixed $d$ the same argument on a sufficiently large bounded
interval about $s_*$ gives the two level crossings and their width.
Finally the logistic profile $f$ satisfies
$|f'|=2f(1-f)$ and $\int_{\mathbb R}|f'|=1$. The exponentially small
errors integrated over length $O(L)$ vanish. Each switch therefore
contributes one to each integral in \eqref{eq:micro-count}, with
vanishing contribution from the complement.
\end{proof}

\subsection{What carries the information at a switch?}

\paragraph{From pathwise estimates to marked laws.}
For a continuous response the event of at least $j$ distinct half
levels below a cutoff in the closed observation window is Borel.
Use increasing $j$-tuples in the window. Strict order and the cutoff
give an open set of tuples, a countable union of compact sets.
The level equations are closed in the tuple and response together.
Projection over each compact set preserves closedness. The infimum
of the last coordinates therefore gives a measurable rank, with
an out-of-window value for absence. Derivatives at these ranks are
measurable by difference quotients. On exceptional infinite lists we
assign count zero. For the limiting list one can sample the Brownian
path itself at the clock nodes and apply the same deterministic
convergence. This gives a measurable version without choosing
random isolating intervals. The pathwise estimates apply along every
convergent sequence of interpolated clocks at almost every Brownian
limit. The closed-set argument in \cite{launch} therefore applies also
to the enlarged observation.

For finite records the two orientations have sharply different
spectral signatures. At a root $s_\circ$ draw an eigenvalue with the
information weights $\pi$ of Lemma~\ref{lem:micro-speed} and put
$p=1/(1+\lambda\exp(2s_\circ))$. At a rising root the law of $p$
approaches $(\delta_0+\delta_1)/2$. At a falling root it approaches
$\delta_{1/2}$. Indeed $\mathbb E_\pi p=1/2$ at the root and
$D_N'(s_\circ)$ tends to $1/2$ or $-1/2$. Equation~\eqref{eq:micro-speed}
makes $\mathbb E_\pi[p(1-p)]$ exponentially small in the first case
and $\operatorname{Var}_\pi p$ exponentially small in the second,
in the coupling of the proof. On a rise the information is split
between eigenvalues far below and far above the displacement variance.
On a fall it concentrates at that variance in relative units.
These conclusions weight directions by their contribution to inference.
They impose no multiplicity assertion on the unweighted spectrum.

\subsection{When does an estimated velocity cross the true velocity?}
\label{sec:micro-score}

Compare simulations at different amplitudes using the \emph{same}
clock and the \emph{same} two Gaussian sequences, independent of the
clock. At each amplitude separately form the generalized least-squares
estimate $\widehat u_N(s)$ of the normalized launch velocity.
Write
\[
 Z_N(s)=\sqrt{\mathcal J_N(s)}\,(\widehat u_N(s)-u_0).
\]
This experiment describes repeated evaluations with common random
numbers. Replacing the noise draws at each evaluation changes the
joint law. For an infinite record use the continuous
version constructed in the proof.

\begin{theorem}[Crossings of the true velocity]\label{thm:micro-score}
Under the assumptions of Theorem~\ref{thm:micro-switch}, assign
independent standard normals $Z_0,\ldots,Z_K$ to the successive
intervals of $[a,b]$ separated by the limiting switches, independently
of the switches. At any finite list of fixed interior levels the errors
$Z_N(cL)$ converge jointly to the normals of their respective
intervals. Centered at the $j$th actual response root $s_j$, the local
error process converges to
\begin{equation}\label{eq:micro-rotation}
 Z_N(s_j+x)\ \Longrightarrow\
 \frac{Z_{j-1}+\exp(x)Z_j}{\sqrt{1+\exp(2x)}} .
\end{equation}
The convergence is joint with the response roots and uniform on
compact $x$ intervals in distribution, using their increasing order.

The points $s/L\in[a,b]$ where $\widehat u_N(s)=u_0$ converge to a
Poisson process of intensity $dc/(2c)$. It retains precisely the
limiting switches at which the adjacent normals have opposite signs.
For each retained switch the limiting offset of that crossing from
$s_j$ in the original $s$ coordinate is
$\log|Z_{j-1}/Z_j|$, with marginal density $1/(\pi\cosh x)$.
Adjacent offsets may share a normal.
\end{theorem}

\begin{proof}
Condition on the clock. At amplitudes $u=\exp(-s)$ and $w=\exp(-t)$
the two errors are centered Gaussian with unit variance. In the
eigenbasis of Lemma~\ref{lem:micro-speed} their underlying observation
noises have cross covariance $\lambda_j+uw$ in direction $j$. Thus
\begin{align}
 \mathbb E[Z_N(s)Z_N(t)\mid\text{clock}]
 &=\frac{u\mathcal J_N(s)+w\mathcal J_N(t)}
 {(u+w)\sqrt{\mathcal J_N(s)\mathcal J_N(t)}}\notag\\
 &=\frac{\cosh(F_N(t)-F_N(s)-(t-s)/2)}{\cosh((t-s)/2)} .
 \label{eq:micro-cov}
\end{align}
The first identity uses the decomposition of
$(\lambda+uw)/((\lambda+u^2)(\lambda+w^2))$ into the two reciprocal
denominators with weights $u/(u+w)$ and $w/(u+w)$.
For $N=\infty$ use the mean-square limit on the original noise
stream. Write $S_N(s)=\sqrt{\mathcal J_N(s)}Z_N(s)$. At fixed $s$,
for $N\le M$ the covariance of $S_N$ and $S_M$ equals
$\mathcal J_N$. Indeed, multiplying the larger inverse covariance
by the cross covariance of the two records restricts its mean
derivative to the prefix. Thus
\[
 \mathbb E[(S_\infty(s)-S_N(s))^2\mid\text{clock}]
 =\mathcal J_\infty(s)-\mathcal J_N(s).
\]
First use $M$ in place of infinity to see that the scores are Cauchy,
then let $M$ tend to infinity. Every finite linear combination
converges in mean square, so its Gaussian law passes to the limit.
This gives \eqref{eq:micro-cov} also at infinite length.

\topic{A common continuous version.}
Write $Z=Z_N$ for fixed clock and $N$, allowing $N=\infty$.
The arithmetic--geometric mean inequality in \eqref{eq:micro-cov} gives
\[
 \mathbb E[(Z(t)-Z(s))^2\mid\text{clock}]
 \le \frac{2(\sqrt u-\sqrt w)^2}{u+w}\le (t-s)^2.
\]
For $s\le t$ use $1-e^{-(t-s)/2}\le(t-s)/2$.
This bound gives more than continuity. For any ordered finite
list in $[l,r]$, the sum of squared successive increments divided
by their respective time gaps has conditional expectation at most
$r-l$. By Cauchy--Schwarz this sum bounds every quotient
$|Z(t)-Z(s)|^2/|t-s|$ on the list, for $s\ne t$. Exhaust the
rational points by finite lists and take increasing maxima of
the quotients. Their supremum still has conditional expectation
at most $r-l$. On one conull event over the intervals $[-m,m]$,
$m=1,2,\ldots$, the rational values therefore extend to a locally
$1/2$-H\"older path. The mean-square bound identifies its values at
each fixed time with the original variables almost surely.
Rational evaluations make the path measurable. The same estimate
on any translated compact interval gives tightness there, uniformly
in the clock and record length.

\topic{Recovering the fit from data.}
For each $s$ in a fixed countable dense set choose at stage
$m$ the first prefix longer than the preceding one for which
$\mathcal J_\infty(s)-\mathcal J_n(s)\le 4^{-m}$. This choice is
measurable in the clock. The mean-square identity, Chebyshev's
inequality and Borel--Cantelli give almost sure convergence of the
centered prefix scores. On input data, divide the
uncentered prefix statistic by $\mathcal J_\infty(s)$ and take its
limit on that subsequence. Under launch $u_0$ the uncentered statistic
equals $\mathcal J_N(s)u_0+S_N(s)$. Thus on one event of probability
one for all these $s$ and every launch, the limit is
$u_0+Z_\infty(s)/\sqrt{\mathcal J_\infty(s)}$. The continuous extension
is measurable since restriction to the dense set is a Borel injection
between standard Borel spaces. Use a fixed default off its image or
when a required scalar limit fails. This constructs the estimated
velocity curve without using the unknown launch.

Work in the clock coupling of Theorem~\ref{thm:micro-switch}.
Use the endpoints $a,b$ as outer anchors and the midpoints
between consecutive limiting switches as inner anchors.
When there are no switches, use just $a$.
For $s<t$ away from switches in distinct intervals both
$F_N(t)-F_N(s)$ and $t-s-F_N(t)+F_N(s)$ tend to infinity when $s/L,t/L$ tend to levels in those intervals away from switches. Indeed the intervening
path contains a positive length in each slope. Within a single
interval one of these two differences tends to zero by the
exponential bounds away from switches. Thus the anchor errors
converge to independent normals, also giving the assertion at
fixed interior levels.

\topic{A quantitative rotation bound.}
Take $l<s_*<r$ in a single switch neighborhood. Suppose $F_N$
differs from the half log of the model in \eqref{eq:micro-model}
by at most $\epsilon$ on $[l,r]$. Write
$(A_x,B_x)=(1,e^x)/\sqrt{1+e^{2x}}$. For every $s=s_*+x$ in this
interval, conditionally on the clock,
\begin{align*}
 &\mathbb E\bigl[(Z_N(s)-A_x Z_N(l)-B_x Z_N(r))^2\bigr]\\
 &\hspace{15mm}\le 3(e^{l-s_*}+e^{s_*-r})+5(e^{2\epsilon}-1).
\end{align*}
Indeed, for horizontal and vertical increments $d,h$ the covariance
is $(e^{-h}+e^{h-d})/(1+e^{-d})$. Replacing $h$ by the model
increment changes it by a factor of at most $e^{2\epsilon}$ in
either direction. Both correlations are at most one. In both
orientations the model gives $A_xA_y+B_xB_y$ at offsets $x,y$.
Put $p=e^{l-s_*}$, $q=e^{s_*-r}$ and $u=e^{2\epsilon}-1$.
The two correlations with the endpoints are at least $A_x-p-u$
and $B_x-q-u$, and the endpoint correlation is at most $p+q+u$.
Expanding the square and using $2A_xB_x\le1$ gives the bound.

The same estimate can be upgraded to a uniform one. Let $R(s)$
be the error after subtracting the weighted anchors from $Z_N(s)$
and put $B=3(p+q)+5u$. On every $[a',b']\subseteq[l,r]$,
\[
 \mathbb E\!\left[\sup_{a'\le s\le b'}|R(s)|^2
       \,\middle|\,\text{clock}\right]
 \le B+4(b'-a')\sqrt B .
\]
To see this, write $d=t-s>0$. Put $h=F_N(t)-F_N(s)$. Twice the covariance deficit is
\[
 \frac{2(1-e^{-h})(1-e^{-(d-h)})}{1+e^{-d}}\le d^2/2
\]
by $1-e^{-y}\le y$ for $y\ge0$ and $0\le h\le d$.
This bounds both the mean-square score increment and the squared
Euclidean increment of the model weight vector. The anchors have
unit variance. Cauchy--Schwarz therefore gives
$\mathbb E[(R(t)-R(s))^2\mid\text{clock}]\le4d^2$, and hence
$\mathbb E[|R(t)^2-R(s)^2|\mid\text{clock}]\le4d\sqrt B$.
On a fine grid the maximum squared error is at most the initial
squared error plus the sum of these absolute increments.
Continuity and Fatou's lemma finish the proof. In particular the
error tends to zero uniformly in mean square on windows whose
lengths grow more slowly than $1/\sqrt B$.

On a smaller interval $[lL,rL]$ about each turn the errors in
the uniform bound decay exponentially. We will extend this estimate
to the entire interval between successive fixed probes and recenter
it at the actual half-response root. The extension uses the same
angular integral as the zero count.

Conditional on the clock, the
expected number of zeros on any compact interval $[l,r]$ is
\begin{equation}\label{eq:micro-rice}
 \frac1\pi\int_l^r\sqrt{D_N(s)(1-D_N(s))}\,ds .
\end{equation}
This is the Gaussian crossing formula in arc-length form
(see Edelman and Kostlan \cite{EK}). We give the argument here.
\topic{One spectrum for all amplitudes.}
There is a recursive construction that links \eqref{eq:micro-cov}
to the score computed from the record. Suppose a tail has information
$X(e)=u^\top(\Lambda+eI)^{-1}u$ with positive diagonal $\Lambda$.
Start with the empty tail. Prepending ratio $r$ and damping $\alpha$
gives the matrix and the mean derivative
\[
 H=\operatorname{diag}(0,\Lambda)+(1,u)(1,u)^\top,
 \qquad g=(r+\alpha,\alpha u),
\]
where the displayed vectors are columns. The tail quadratic form
controls every coordinate except the first, which the added square
then controls. Thus $H$ is positive definite. For $X=X(e)$,
\[
 (H+eI)^{-1}g=
 \frac{(r+\alpha+rX,\;(\alpha e-r)(\Lambda+eI)^{-1}u)}
      {1+e+eX}.
\]
Taking the inner product with $g$ gives the information recursion.
Diagonalizing $H$ once gives the new spectrum and load at every $e$.
The same two-amplitude covariance follows by multiplying the two
innovation score recursions on a common bath. Their joint Gaussian
projections thus agree with those of the spectral scores. Continuity
identifies the laws on continuous paths, which suffices to transfer
the zero count.

\topic{Excluding one-sided zeros.}
One normal coordinate suffices at all record lengths. Put $e=e^{-2s}$
and let $X$ be the tail information at that variance after the
first step. The coefficient of $\eta_0$ in the normalized score is
\[
 h(s)=\frac{\sqrt e\,(r_0+\alpha+r_0X)}
             {(1+e+eX)\sqrt{\mathcal J_N(s)}}>0 .
\]
For finite records this is the first component of the inverse
covariance applied to the mean derivative, multiplied by $\sqrt e$
and normalized. For the infinite record take, at each rational $s$,
a subsequence along which the finite scores converge almost surely.
Their coefficients converge by convergence of the tail information.
On the common conull set, two samples differing only in $\eta_0$
therefore have score difference $h(s)$ times the difference of
those coordinates. Continuity extends this identity to every $s$.

On a compact interval the minimum and maximum both increase
strictly with $\eta_0$ among these samples. Conditional on the other
coordinates, each can equal zero for at most one value of $\eta_0$.
Fubini's theorem and the atomless normal law exclude both events
simultaneously on every compact interval with rational endpoints.
Thus almost surely every neighborhood of every interior zero
contains both signs.

On any fixed sequence of uniform meshes with spacing tending to
zero, grid values are almost surely nonzero. Each sign change gives
a distinct interior zero. Conversely, in disjoint neighborhoods
of any finite selection of interior zeros, every sufficiently fine
mesh detects at least one change per neighborhood. Thus the counts
converge even if the meshes are not nested. Fatou's lemma and the
pathwise lower bound by the mesh counts give equality of the limiting
mean and the expected zero count. For two unit Gaussian readings with correlation
$R$ the sign disagreement probability is $\arccos(R)/\pi$
by planar rotational symmetry. In the covariance deficit formula above,
on each compact interval $h/d$ tends uniformly to $D_N(s)$ as
$d\downarrow0$. Thus $\sqrt{2(1-R)}/d$ tends uniformly to
$\sqrt{D_N(s)(1-D_N(s))}$. Replacing the chord by its angle
preserves the limit since $\sin x/x\to1$. The mesh sums give
\eqref{eq:micro-rice}, including finiteness, without differentiating
the random paths.

\topic{When the endpoint signs suffice.}
Here is a finite bound for a single switch. Keep $p,q,u$ from
the rotation estimate and suppose the slope differs from its model
by at most $\tau$ on $[l,r]$. Let $M$ count the interior zeros
and $I$ indicate opposite endpoint signs. Then
\[
 \Pr(M>I\mid\text{clock})\le
 \frac{(r-l)\sqrt\tau+\arcsin(\min\{1,p+q+u\})}{\pi}.
\]
Indeed $M-I$ is a nonnegative integer almost surely. The function
$y(1-y)$ is $1$-Lipschitz on $[0,1]$. The square root in
\eqref{eq:micro-rice} thus exceeds its model value by at most
$\sqrt\tau$. The model integral divided by $\pi$ is at most
$1/2$, using the primitive $\arctan(e^x)$ before division.
Subtract the endpoint disagreement probability and use the
correlation bound above. The error vanishes exponentially on
the local intervals just chosen.

The exponential bounds in the switch proof show that
\eqref{eq:micro-rice} over $[aL,bL]$ converges in the coupling to
$K/2$. Each local profile contributes
$\pi^{-1}\int_{\mathbb R}(2\cosh x)^{-1}\,dx=1/2$.
On a closed interval away from turns the steady estimates give
$L\sqrt{D_N(1-D_N)}\to0$ uniformly. For either horizon this proves
joint convergence of the conditional expected count and the marked
response roots, with no uniform integrability assumption on clock
averages. This argument does not interchange the limit and an
expectation over clocks.

\topic{A joint limit with actual crossing positions.}
Write $J(I)$ for the integral in \eqref{eq:micro-rice} on an interval
$I$. On every such interval the score satisfies
\[
 \mathbb E\!\left[\sup_{s,t\in I}|Z_N(t)-Z_N(s)|^2
              \,\middle|\,\text{clock}\right]\le \pi^2 J(I)^2 .
\]
Indeed, the $L^2$ norm of a score increment is
$2\sin(\theta/2)\le\theta$ where $\theta$ is its disagreement angle.
On each regular grid the sum of the absolute increments dominates
every pairwise difference on that grid, and the triangle inequality
bounds its $L^2$ norm by the sum of the angles.
These sums tend to $\pi J(I)$ by the preceding calculation.
Continuity and Fatou's lemma give the bound.

Both endpoints have standard normal scores and are almost surely
nonzero. If $K=0$ take the empty list of cells. Since
$J([aL,bL])\to0$, the probability of any zero tends to zero.
Otherwise use one fixed scaled probe between successive limiting turns,
with the two interval endpoints as outer probes. On the portions
between a probe and the nearest end of a local interval $[lL,rL]$,
$J$ tends to zero. Thus each local endpoint score can be replaced by
the corresponding probe score in the uniform mean-square approximation.
On the two added portions the weights tend uniformly to $(1,0)$
or $(0,1)$, respectively, so the approximation extends over the
entire cell. The bound on increments of the weight vector also
permits replacing the model center $s_*$ by $s_j$, since
$|s_j-s_*|=o(1)$. Summing the mean-square bounds over the finitely
many cells gives joint control. In particular the approximations
hold on every fixed compact interval of offsets for all large $L$.

Here is a quantitative way to locate every zero at once. Let
$U,V$ be the adjacent probe scores, $m>0$, and suppose both
magnitudes exceed $m$. If the uniform error on the cell is less than
$m(e^\epsilon-1)/(e^\epsilon+1)$, each zero has $UV<0$ and offset
$x$ from $s_j$ satisfying $\bigl|x-\log|U/V|\bigr|<\epsilon$. Indeed
$A_x|U|+B_x|V|\ge m$, whereas $|A_xU+B_xV|$ is below the error
threshold. This forces cancellation and places
$B_x|V|/(A_x|U|)$ strictly between $e^{-\epsilon}$ and
$e^\epsilon$. The probe marginals are standard normal. First send
$L$ to infinity and then $m$ to zero.

The number of adjacent probe disagreements is a lower bound on the
zero count and their conditional expectations have the same limit.
The nonnegative integer difference therefore vanishes in conditional
probability. Hence each retained cell has exactly one zero and there
are no others, with probability tending to one. The same conclusion
holds for moving probes tending to the fixed scaled probes and
remaining in $[a,b]$. Their adjacent correlations tend to zero
because each moving cell contains a fixed smaller cell straddling
the turn, and the covariance formula bounds the larger interval's
correlation by twice that of the smaller one. The two complementary
energy increments are nondecreasing under enlargement. Each selected
zero lies in both versions of its cell with probability tending to
one, by the offset estimate and tightness of the log ratios.

For a measurable convention on exceptional outcomes, store in each
cell the whole translated curve with the compact-open topology, a
retention indicator and the offset of the first interior zero for
opposite probe signs, using zero for the absent offset.
The infimum of the interior zeros with the right endpoint adjoined
is Borel by testing for a zero in open subintervals. The joint law
of this vector converges to the vector built from the same consecutive
independent normals throughout. Indeed the curve approximation
and the offset bounds hold simultaneously and the limiting map
from probe values is continuous off the coordinate hyperplanes.

The same convergence holds jointly with the errors at any finite
list of fixed interior levels. Adjoin these levels to the probe
vector before taking the Gaussian limit. Almost surely none is
a turn. The limiting label of a level is the number of preceding
turns, so a repeated level reuses exactly the same normal. Each
anchor has its own successive label. The argument above now applies
to the enlarged vector.

Conditional on the limiting switches, adjacent
sign disagreements are independent fair bits, since the first sign
and all these bits determine the original independent signs.
For a partition, concatenate the bits in order. An interval
containing $n$ turns uses the next $n$ bits and shares its last
normal with the following interval. A prescribed bit string still
has probability $2^{-\sum n}$ conditional on all block sizes.
Splitting each Poisson count now gives independent retained and
discarded counts on all intervals, each at half intensity. The ratio of two
independent standard normals is standard Cauchy, and the signs are
independent of the magnitudes, giving the offset density.

For the observed list take the midpoint between each pair of
successive rescaled response roots, with the same outer anchors.
For each count $k\ge0$ choose a continuous test of the ordered
response record, fixed-level scores, the $k$ translated curves, indicators and offsets,
and an extra real coordinate. Require one common bound on the tests.
Use the test indexed by the observed count, inserting a deterministic
sequence $r_L\to r$ as the extra coordinate. On every sequence tracking
a strict path the observed count eventually equals its limiting value,
so convergence of the conditional expectations follows from the
fixed-count result. These expectations are measurable up to completion
by countable selection, since rational evaluations determine the
continuous path law. The extended mapping theorem for the clock gives
convergence in distribution of these conditional expectations.
Clipping the identity to the common bound gives convergence of their
means. This proves convergence of the entire list, with no count cutoff.

For a reported crossing with offset $x$ in cell $j$, its rescaled
location is $s_j/L+r_Lx$ with $r_L=1/L$. Multiply this coordinate
by the retention indicator, assigning zero to absent entries.
This is continuous in the recorded data and $r_L$, and at $r=0$
it places each retained point at its limiting switch. Outside the
failure event for the partition and zero count, this list is in
bijection with the actual crossings. Indeed, the first interior zero
in each retained cell is then the unique one there and all zeros
are accounted for. Neither outer endpoint is a zero almost surely,
by the standard normal marginal. Applying the same clock argument to
the conditional failure probability shows that it tends to zero
after averaging over the clock.
\end{proof}

\subsection{A finite lower bound on crossing probability}
\label{sec:finite-crossing}
Fix a finite nonempty schedule. Choose two log inverse amplitudes $s<t$
without inspecting the Gaussian draws. Suppose the two endpoint values of
$D_N$ are $d$ and $1-d$ in either order, $0<d<1/2$. Then
\[
 \Prob\{Z_N(s)Z_N(t)<0\mid\text{clock}\}
 \ \ge\ \frac12-\frac{2}{\pi}\arcsin\sqrt d .
\]
For a passage from $0.1$ to $0.9$ the bound is approximately $0.2952$.
It bounds both the probability of at least one crossing and the expected
number of crossings from below. No assumption on the distribution of the
clock enters this bound.

To see this, represent each standardized error by a unit vector acting on
the common Gaussian draws. The two blocks corresponding to velocity and
displacement innovations have squared norms $1-D_N$ and $D_N$, respectively,
by the spectral formula. Cauchy--Schwarz on each block bounds the correlation
above by $2\sqrt{d(1-d)}$. For a centered Gaussian pair with unit variances
and correlation $r$, the polar angle in the plane of the two coefficient
vectors is uniform. The sectors with opposite signs have total angle
$2\arccos r$. Dividing by $2\pi$ proves the bound. For one spectral line,
the error has the sign of $\sqrt{\lambda}X+\exp(-s)Y$ with independent
standard normals $X,Y$. Both block bounds are equalities and almost surely
there is at most one zero, so all three lower bounds are sharp.

There is a second way to see the expected-count bound. The angle
$\theta(s)=\arcsin\sqrt{D_N(s)}$ measures the split between the two
noise blocks. For a finite record both blocks have positive squared norm
at every finite $s$. Lemma~\ref{lem:micro-speed} gives
\[
 |\theta'(s)|=\frac{|D_N'(s)|}{2\sqrt{D_N(s)(1-D_N(s))}}
 \le \sqrt{D_N(s)(1-D_N(s))}.
\]
The integral on the right is the arc length of the standardized score
curve between the two amplitudes. By the crossing formula in the proof
of Theorem~\ref{thm:micro-score}, the conditional mean number of zeros
is this length divided by $\pi$. A complete passage changes the angle
by $\pi/2-2\arcsin\sqrt d$ in absolute value, giving the same bound.

The two arguments distinguish a probability from a mean. A lower
bound on the mean alone could be explained by a few samples with
many zeros. The endpoint argument rules out that explanation here.
Both arguments require the endpoints to be chosen independently of the
bath conditional on the schedule. Selecting a passage after inspecting
the velocity estimates can change their conditional distribution.

\clearpage
\subsection{A finite record can have extra crossings}
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{crossings.pdf}
\caption{\textbf{Two examples using the same Gaussian draws across amplitudes.} The top panels show sensitivity of precision to reducing the noise. Dashed lines mark detected crossings of $D_N=1/2$. The lower panels show standardized estimation errors. Each column uses a separate clock and Gaussian sample.}
\end{figure}
The first example has an error sign change near $s=18.25$, where the response stays near zero. A second occurs near the prominent switch around $s=55.6$. The other example has two large switches, only the first of which accompanies a detected sign change. These are finite examples. The absence of extra crossings in the limiting point process need not hold at the plotted lengths.

The examples use the original constant relative noise, $\alpha=0.7$, and 24,576 fair binary log ratios $\pm1$. We plotted $8\le s\le96$ in increments of $1/8$ and used adjacent sign changes. The seeds 481205 and 481210 were selected from six examples to show both behaviors. For a backward step with tail precision $x$ and tail score $V$ the new score is
\[
 (\alpha-\beta_i)\xi_i+\frac{\sqrt e(\alpha+r_i+r_i x)}{1+e+ex}\eta_i+\beta_i V,
 \qquad \beta_i=\frac{e\alpha-r_i}{1+e+ex}.
\]
Indeed the minimum-norm innovation change for the unit mean derivative has these first two components, with tail change multiplied by $\beta_i$. Its scalar product with the noise vector is the score. The share of its squared norm contributed by the displacement draws is $D_N$. The calculation avoids subtracting nearly equal positions at small amplitudes. It assumes the innovations of the simulated model are available to generate the examples.

\clearpage
\subsection{The two switch profiles are dual}
Return briefly to the symmetric noise calibration of Section~\ref{sec:mirror}, with ratios bounded above and away from zero and $N=\infty$. Write $D,\bar D$ for the two sensitivities. Logarithmic differentiation of the exact product gives
\begin{equation}\label{eq:dual-slopes}
 \frac{J}{J+d}D+\frac{\bar J}{\bar J+d}\bar D
       =\frac{1}{1+d^2\exp(-2s)} .
\end{equation}
Dividing each observation in \eqref{eq:adjust} by $\sqrt{H(r_i)}$ restores a scalar displacement variance, so the spectral argument of Lemma~\ref{lem:micro-speed} applies. Assume the functional central limit theorem of Section~\ref{sec:microscopic} for the paired-root claims below. The proof of Theorem~\ref{thm:micro-switch} still works. Replace each resistance summand by $H(r_{j-1})\exp(-2S_j)$, and the single-step displacement variance in \eqref{eq:micro-high} by $H(r_i)\exp(-2s)$. The cost of the final jump to zero is divided by the corresponding $H$. These changes preserve all strict exponential separations. To exclude an identically half slope even before passage to the limit, try the successive gaps $\alpha^i$, starting at one. They have zero velocity cost. Since $2H(r)=(r+\alpha)^2+(1+\alpha r)^2$, their displacement cost gives
\[
 J_\infty(t)\le\frac{1}{t}\sum_{i\ge0}\alpha^{2i}
 \frac{(r_i+\alpha)^2}{H(r_i)}
 \le\frac{2}{t(1-\alpha^2)}.
\]
A constant half slope would require $J_\infty(t)$ proportional to $t^{-1/2}$, impossible as $t\to\infty$. Here the argument of $J_\infty$ denotes the variance multiplier.

On each compact interval of positive scales both precisions grow at least exponentially in $L$ in the coupling. Indeed, before the smallest target range is reached, both signs of the Brownian path have already attained strictly positive heights in their respective orientations. Use the pre-range estimate of Theorem~\ref{thm:depth} at a sufficiently early rational time and monotonicity in $s$ and length. Thus \eqref{eq:dual-slopes} gives $D+\bar D=1+O(\exp(-\gamma L))$ uniformly there for some path-dependent $\gamma>0$.

Consequently each rising root has a falling partner in the exchanged experiment, and conversely, with separation exponentially small even in the unscaled coordinate $s$. To see this, work on a slightly larger compact interval. The logistic profiles bound the absolute derivatives away from zero near the half levels, so the uniform complementary error bounds the displacement of the unique partner. There are almost surely no limiting switches at the prescribed endpoints. The two halving gains at these paired roots approach $5/2$ and $8/5$. Their product is four. The identity thus relates two different local mechanisms in the observations, one concentrating on a single spectral scale and the other splitting across two separated scales.

\clearpage
\section{Reading the clock from the information curve}
\label{sec:inverse}

Suppose the timing schedule is hidden. For each displacement amplitude
we are told just one number, the exact information about a scalar launch
velocity at known initial position. Can those numbers reveal the order of
the steps? The answer depends sharply on what is known about the clock.
For a binary clock a single well-chosen amplitude encodes the whole
infinite sequence. For continuously varying drifts and damping, a record
of length $N$ requires $2N-1$ readings in the worst case.

A reading here is a property of a probability law. It could equivalently
be specified by the exact optimal testing error for a fixed nonzero
velocity difference. All readings use the same schedule. We assume access
to these values, with no claim that one simulated trajectory supplies them.
The recovery of coefficients from a scalar resolvent has a classical
precedent in the inverse spectral analysis of Jacobi matrices by Gesztesy and Simon \cite{GS}. In our experiment a minimum
on the positive variance axis identifies a particular physical step.

\subsection{A noise level at which the future contributes nothing}

Write $x=\epsilon^2>0$. At each step $i$ allow arbitrary positive drift
ratio $r_i$, damping multiplier $\alpha_i$ and kick scale $\sigma_i$.
The independent extra displacement has standard deviation
$b_i\sigma_i\sqrt{x}$. We keep the position-dependent kicks and exact
observations of the split experiment. Write $\sigma_{-1}=1$ in the
chosen velocity units, so the first information is for the physical
velocity. Introduce
\[
 u_i=\frac{\sigma_{i-1}}{\sigma_i}r_i,\qquad
 v_i=\frac{\sigma_{i-1}}{\sigma_i}\alpha_i .
\]
Here $v_i$ denotes a coefficient. Let $K_i(x)$ be the
information in the remaining record starting at $i$, for the incoming
velocity in units of $\sigma_{i-1}$ with incoming position known. At
constant unit kick scale $K_0(x)=J_N(\sqrt{x})$.

\begin{theorem}[Inverse clock]\label{thm:clock-inversion}
On an infinite schedule the curve $K_0$ determines every pair $(u_i,v_i)$.
On a nonempty finite schedule it determines the length $N$, every pair
before the last and exactly the sum $u_{N-1}+v_{N-1}$ at the last step.
These quantities also suffice to specify the curve. The values on any
set with an accumulation point in $(0,\infty)$ suffice for the same
conclusions.
\end{theorem}

\begin{proof}
Suppress the step index and write $K$ for its information and $W$ for
the next information, taking $W=0$ for the empty tail. A unit incoming
gap and next gap $y$ in their respective units give the cost
$(y-v)^2+(y+u)^2/x+Wy^2$. Minimizing and rearranging gives
\begin{align}
 K(x)&=\frac{(u+v)^2+(u^2+xv^2)W(x)}{1+x+xW(x)},\label{eq:inverse-map}\\
 (1+x)K(x)&=(u+v)^2+
   \frac{(u-vx)^2W(x)}{1+x+xW(x)}.\label{eq:inverse-min}
\end{align}
The choice $y=0$ bounds $K(x)$ by $v^2+u^2/x$. The recursion therefore
passes to infinite records by monotone limits of prefix information.

A nonempty tail gives $W(x)>0$ for every $x>0$. Thus $(1+x)K(x)$ has
a unique minimum at $x_*=u/v$, of value $(u+v)^2$. This gives both
coefficients. At this particular variance the very first position already
has the full information. Away from $x_*$ put
\[
 T(x)=\frac{(1+x)K(x)-(u+v)^2}{(u-vx)^2},\qquad
 W(x)=\frac{(1+x)T(x)}{1-xT(x)} .
\]
The missing point is filled by continuity. A constant $(1+x)K(x)>0$
signals the last step. These rules give the stated uniqueness by
iteration. Conversely all finite prefix recursions, or the full finite
recursion with the specified last sum, give sufficiency.

To justify continuity and the assertion about accumulation points,
remove the known force contributions and divide each adjusted displacement
by its second drift and kick scale. The noise matrix from velocity draws
is lower triangular $B$ with unit diagonal. The additional noise matrix
is $\sqrt{x}$ times the identity. If $m$ is the mean change for unit
incoming gap, finite information is
\begin{equation}\label{eq:inverse-spectral}
 m^\top(BB^\top+xI)^{-1}m=\sum_j\frac{w_j}{x+\lambda_j},
 \qquad w_j\ge0,\quad \lambda_j>0 .
\end{equation}
For complex $z$ in the right half-plane its absolute value is bounded
by the same expression at $\operatorname{Re}z$, hence by
$v^2+u^2/\operatorname{Re}z$ uniformly in prefix length. Montel's theorem
gives locally uniform subsequential limits. They agree on the positive
axis and hence everywhere in the half-plane by the identity theorem.
This proves analyticity and the assertion for any such set of readings.
\end{proof}

\topic{What a thermal calibration adds.}
Known kick scales give $r_i,\alpha_i$ separately whenever their pair
is identified. Without calibration, arbitrary replacements
$\sigma_i\mapsto d_i\sigma_i$ with $d_i>0$, $d_{-1}=1$, accompanied by
$(r_i,\alpha_i)\mapsto(d_i/d_{i-1})(r_i,\alpha_i)$ preserve every pair.
These rescalings exhaust the ambiguity on an infinite schedule.
For a thermal bath with known $\gamma,\kappa>0$,
$\alpha_i=\exp(-\gamma h_i)$ and $\sigma_i^2=\kappa(1-\alpha_i^2)$,
the elapsed times satisfy
\[
 \sum_{j=0}^n\left(\prod_{i=0}^j v_i\right)^{-2}
 =\kappa\left[\exp\left(2\gamma\sum_{i=0}^n h_i\right)-1\right].
\]
Indeed the product telescopes to $(\prod_{i=0}^j\alpha_i)/\sigma_j$.
The squared reciprocal is the
difference of the two successive exponentials multiplied by $\kappa$.
This recovers each duration for which the pair is identified, and hence
the two drifts if their sum is $h_i$. At finite length a known total time
also fixes the last duration and separates the last pair.

\begin{corollary}[The halving curve alone]\label{cor:gain-inversion}
Suppose $\sigma_i=1$, $\alpha_i=\alpha\in(0,1)$ is known and the
positive ratios are bounded. Every schedule of length at least two,
including an infinite one, is determined
by $K_0(x/4)/K_0(x)$ on any set with an accumulation point in
$(0,\infty)$. Thus the exact gain curve can distinguish clocks that
have identical limiting switching laws.
\end{corollary}
\begin{proof}
Write $K=K_0$. From \eqref{eq:inverse-spectral},
$xK(x)\to\sum_{j<N}(r_j+\alpha)^2\alpha^{2j}$ as $x\to\infty$.
Indeed the adjusted mean changes have entries $(r_j+\alpha)\alpha^j$.
At infinite length the displayed convergent series
bounds $xK(x)$ from above, and each finite prefix supplies its own
lower bound in the limit. If two gain curves agree, analyticity gives
agreement for all $x>0$. Hence $K(x)/\widetilde K(x)$ is unchanged by
$x\mapsto4x$. Its positive limit at infinity forces a constant ratio.
For length at least two the minimizing variance in
\eqref{eq:inverse-min} determines $r_0$ because $\alpha$ is known.
The minimum value then fixes the missing factor. A single-step record
has the same gain curve for every first ratio.
\end{proof}

\subsection{An exact count for continuously varying clocks}

\begin{theorem}[Sharp number of readings]\label{thm:clock-count}
For a known finite length $N\ge1$ take the $2N-1$ parameters consisting
of the first $N-1$ pairs and the last positive sum. Any $2N-1$ distinct
positive variances identify these parameters, with nonsingular Jacobian
everywhere. Fewer readings cannot guarantee identification, even with
deterministic adaptive choices. The lower bound already holds with
$\sigma_i=1$, freely varying $r_i>0$ and $0<\alpha_i<1$.
\end{theorem}

\begin{proof}
For length $N$ the response has the form $P/Q$, with coprime
polynomials of degrees $N-1,N$ respectively and $Q$ monic with
$Q(0)=1$. Indeed, start with $(P,Q)=(0,1)$ for length zero and apply
\[
 (P,Q)\longmapsto
 \big((u^2+xv^2)P+(u+v)^2 Q,\ xP+(1+x)Q\big).
\]
All coefficients stay nonnegative, giving the stated degrees and
normalizations. The determinant $(u-vx)^2$ can vanish only at a positive
argument where the new denominator is strictly positive. Thus the two
new polynomials have no common zero. By \eqref{eq:inverse-spectral}
there are exactly $N$ simple poles $-\lambda_j$ with positive residues,
and $\prod_j\lambda_j=1$.

Suppose another response $\widetilde P/\widetilde Q$ agrees at all
$2N-1$ variances. If $P\widetilde Q-\widetilde P Q$ is nonzero, its degree
is at most $2N-1$, so it has a strict constant sign on the negative
axis. In particular no poles are shared. At the ordered poles of $P/Q$,
$P(-\lambda_j)$ alternates in sign since each residue is positive.
Thus $\widetilde Q$ must change sign in every gap. Interchanging the
curves gives strict interlacing. All the ordered pole magnitudes of one
curve are then larger than their counterparts, contradicting equality
of the products. Apply Theorem~\ref{thm:clock-inversion}.

For the Jacobian, suppose a parameter variation leaves all readings
unchanged to first order. The numerator $\dot P Q-P\dot Q$ has the
same degree bound. If nonzero it again has one strict sign on the
negative axis. At $-\lambda_j$ its value is
$-w_j\dot\lambda_j Q'(-\lambda_j)^2$. Thus all pole magnitudes would
move strictly in the same direction, impossible at constant product.
Consequently $\dot K=0$ as a function. The minimum in
\eqref{eq:inverse-min} is nondegenerate whenever a tail exists, so
differentiating its stationarity condition and value gives
$\dot u=\dot v=0$. Invert away from the minimum and repeat. The final
sum has zero variation too.

Fix any transcript with fewer than $2N-1$ distinct variances. Extend its panel to $2N-1$ distinct positive variances and perturb one of the added answers, leaving all original answers fixed. By the inverse function theorem this is possible in every sufficiently small neighborhood of the original parameters. One may hold the ratio of the final pair fixed and preserve any strict upper bound on all damping coefficients. The deterministic rule asks exactly the same questions in order, since every answer it sees is unchanged. This proves ambiguity at each such transcript, even if a variance is queried repeatedly.
\end{proof}

\topic{An infinite clock can hide its entire tail.}
Even with the whole positive sequence $(v_i)$ prescribed, every deterministic rule that terminates after finitely many readings on every infinite clock has a transcript constant on all continuations of a finite prefix. Indeed, at the next query $x$, set the next unused $u_i=xv_i$. This makes that step's response independent of its tail at $x$. All earlier answers were already fixed. If this construction continued forever, the resulting infinite clock would contradict termination. At the stopping prefix even changing a single later coefficient leaves the transcript unchanged. The statement concerns continuous choices of $u_i>0$.

\subsection{One reading for a binary clock}

\begin{theorem}[Binary identification]\label{thm:binary-inverse}
Take $\sigma_i=1$, known constant $\alpha>0$ and ratios in
$\{\ell,h\}$ with $0<\ell<h$. Any single variance
$\ell/\alpha<x<h/\alpha$ identifies the entire clock, finite or infinite,
including its length. In particular one can choose the midpoint of this interval
without first estimating the tail.

More precisely, at a fixed $x$ let $T_r$ be the map of the tail in
\eqref{eq:inverse-map} with $u=r$, $v=\alpha$, and let $m,M$ be the
positive fixed points of $T_\ell,T_h$, respectively. A reading identifies
every infinite binary clock exactly when
\[
 x\notin\{\ell/\alpha,h/\alpha\}
 \quad\text{and}\quad T_\ell(M)<T_h(m).
\]
\end{theorem}
\begin{proof}
Each map is nondecreasing and strictly increasing off its exceptional
variance, by the squared determinant above. For any nonnegative tails $a,b$ and any $x$ in the open interval,
the zero-gap trial and the zero-tail bound give
\[
 T_\ell(a)\le\alpha^2+\ell^2/x
 <\alpha(\ell+\alpha)<\alpha(h+\alpha)
 <\frac{(h+\alpha)^2}{1+x}\le T_h(b).
\]
The strict separation exceeds $\alpha(h-\ell)$ regardless of the tails.
Neither map is constant in this interval, so we can invert successively. Zero is the
empty record and every nonempty record gives a positive value.

For the exact criterion, each map has a unique positive fixed point
by its quadratic equation. The maps increase strictly with $r$, so
$m<M$. Every infinite response lies in $[m,M]$ by comparison of
finite prefixes to the two constant clocks iterated from zero. The
two images of this interval are $[m,T_\ell(M)]$ and $[T_h(m),M]$.
If they are disjoint and both maps are injective, the inverse works
again. A constant map loses its whole tail. If the intervals overlap,
they cover $[m,M]$. Every value in this interval admits a sequence
of inverse choices. To see that its code gives that value, note that
a positive fractional linear map $T$ here satisfies
$0\le yT'(y)/T(y)<1$ for $y>0$ by direct differentiation. The two
maps thus contract logarithmic distances by a common factor below
one on $[m,M]$. Comparing the chosen inverse tail with the actual
infinite tail shows that the discrepancy at the start vanishes.
An overlap point therefore admits two distinct first symbols.
\end{proof}

There is also a variance at which a halving test can lose an infinite
amount of detail. Let $h=4\ell$ and set $x=h/\alpha$. The denominator
of $K_0(x/4)/K_0(x)$ loses all dependence on the tail at the first
high symbol, and the numerator does so at the first low symbol.
On infinite binary clocks the response therefore takes only countably
many values. It depends at most on the first symbol and the length of
its initial run, including an infinite run.

\topic{How many symbols can one resolve?}
Fix a variance in this open interval. Set
\[
 U=\alpha^2+h^2/x,\qquad
 b=\frac{\min\{(\ell-\alpha x)^2,(h-\alpha x)^2\}}{(1+x+xU)^2}.
\]
Every suffix value lies in $[0,U]$ and $0<b<1$ since
$0<\alpha x-\ell<h<1+h^2$. For $y,z$ in this interval,
\[
 |T_r(y)-T_r(z)|
 =\frac{(r-\alpha x)^2|y-z|}{(1+x+xy)(1+x+xz)}\ge b|y-z|.
\]
For two infinite clocks first differing at index $m$ counted from zero,
the initial readings thus differ by more than $b^m\alpha(h-\ell)$.
Absolute error at most $b^{m-1}\alpha(h-\ell)/2$ suffices to identify
the first $m\ge1$ symbols. Indeed, any two clocks consistent with such
a reading have the same prefix by the strict bound above. Conversely,
choose one infinite extension
per word of length $m$. Two of the $2^m$ values in $[0,U]$ are at most
$U/(2^m-1)$ apart, so a worst-case error radius at least
$U/[2(2^m-1)]$ prevents guaranteed recovery. Thus the number of
symbols recoverable with a uniform guarantee grows logarithmically
in the reciprocal error at fixed interior variance.

\topic{The price of exactness.}
A fixed positive variance gives exponential suppression of differences
beyond a long common binary prefix, by the same contraction argument.
Near the exceptional variance, the factor for the low symbol tends to
zero. An amplitude that cleanly distinguishes the first step can make
the rest exceptionally hard to read.
For a uniform bound even over \emph{all} positive variances, take
$0<r_i,\alpha_i\le\rho<1$ and unit kick scales. The tail derivative
$(r_i-\alpha_i x)^2/(1+x+xW)^2$ is at most $\rho^2$.
Also $(1+x)K_i\le4\rho^2+\rho^2(1+x)K_{i+1}$.
Thus two clocks sharing their first $m$ steps satisfy
\[
 \sup_{x>0}(1+x)|K_0(x)-\widetilde K_0(x)|
 \le\frac{4\rho^{2m+2}}{1-\rho^2}.
\]
This bound follows first for finite records and then by monotone
limits. Exact identifiability does not guarantee recovery with
finite precision.

\section{How much of a timing bias can the response reveal?}
\label{sec:bias}

Here the unknown is a parameter of the \emph{schedule distribution}.
Imagine receiving a report of launch precision at several noise levels
for one common schedule. The reported precision is conditional on the
schedule. The schedule itself is withheld. This differs from estimating
a launch velocity from a sample of molecular positions.

Write $W_t=B_t+\delta t$ for Brownian motion of unit variance rate with
drift $\delta$. At the first time $\tau_c$ its range reaches $c$, let
$A(c)$ be its running maximum and $I(c)$ the active slope of $A$,
equal to one at an expanding maximum. Use the outgoing slope at turns.
Let $P_\delta$ be the law of the entire continuous curve $A$ on $c>0$.
The range variables below are the maximal ranges of Tanr\'e and
Vallois \cite[Theorem~2.2 and Remark~2.3]{TV}. We use their laws
to calculate the likelihood of an observed curve.

Our results distinguish three observations. One bit suffices for an
optimal decision between opposite biases at a prescribed range. Over
all ranges, the entire sequence of turns is minimal sufficient for
estimating a positive bias, yet carries finite Fisher information.
For the prelimit precision, the available information depends sharply
on how finely one reads the curve. The clock time of the ultimate
minimum gives a benchmark for the information retained by the limit.

\subsection{The sign of a bias}

For $\delta>0$ the switch rates per unit range, from upper to lower
and from lower to upper respectively, are
\[
 q_+(c)=\frac{2\delta}{\exp(2\delta c)-1},\qquad
 q_-(c)=q_+(c)+2\delta .
\]
Indeed, starting at the upper end at range $c$, the probability of
remaining there as the growing end until range $d>c$ is
$(1-\exp(-2\delta c))/(1-\exp(-2\delta d))$. This is the exit
probability before hitting the old minimum. Reflect for the other end,
differentiate in $d$ at $c$, and restart at each turn. The formulas
have the common zero-drift limit $1/c$. The turn process at nonzero
drift is not Poisson \cite[Remark~2.3]{TV}.

\begin{theorem}[One decision at a prescribed range]\label{thm:onebit}
For equal prior probabilities of $\delta$ and $-\delta$, $\delta>0$,
the test choosing positive drift when $I(C)=1$ is optimal for the
entire curve through $C$, even for the Brownian path stopped at
$\tau_C$. Its error probability is
\[
 \frac{1+(t-1)\exp(t)}{(\exp(t)-1)^2},\qquad t=2\delta C.
\]
\end{theorem}
\begin{proof}
Under negative drift the likelihood ratio for positive drift through
time $u$ is $\exp(2\delta W_u)$ by the Gaussian increment densities.
Stop this martingale at $\tau_C$, using $|W_{u\wedge\tau_C}|\le C$
and almost sure finiteness of the stopping time. At this deterministic
range the path almost surely stops at a strictly positive maximum
or a strictly negative minimum. The sign gives the stated test and
the left derivative of $A$ reads it. Indeed there is almost surely no
switch at $C$, by the continuous exit laws.

Under positive drift $A(C)\ge x$ for $0<x<C$ precisely up to null
events when $W$ reaches $x$ before $x-C$. Hitting the latter first
makes a lower minimum immediately, precluding the upper target before
the range stops. The exit formula gives density
$2\delta\exp(2\delta x)/(\exp(2\delta C)-1)$ on $(0,C)$.
Thus $\E_\delta A(C)=C/(1-\exp(-2\delta C))-1/(2\delta)$.
Differentiating this expectation gives $\Prob_\delta\{I(C)=1\}$
by the unit Lipschitz bound. Reflection gives the same error under
negative drift.
\end{proof}

For a clock with scaled partial sums converging to $W$ on compact
time intervals and $N/L^2\to\infty$, the response argument at fixed
$C$ applies unchanged. Its path conditions have probability one
under either drift by absolute continuity on every finite time interval,
then exhaustion over integer times. Thus the bit
\[
 \mathbf 1\{J_N(\exp(-CL)/2)>2J_N(\exp(-CL))\}
\]
attains this error in the limit. Optimality here refers to the stopped
Brownian experiment and equal-prior sign loss. The decision rule is
independent of the magnitude of the bias. It remains optimal for
any common prior on its positive magnitude under the two signs,
with error obtained by averaging the formula above.

\subsection{The likelihood of all turns}

For positive drift there is almost surely a last switch, after which
the upper end grows forever. Write the successive switch ranges in
\emph{decreasing} order as $R_1>R_2>\cdots\downarrow0$. On each
bounded physical time interval the drifted and centered path laws
are equivalent. Hence the usual local finiteness away from zero and
accumulation at zero persist. The ultimate minimum occurs at finite
time since $W_t\to+\infty$. This gives the last switch when the
subsequent ascent returns to the preceding maximum. The curve and
the ordered sequence determine each other, by taking slope changes
in one direction and integrating alternating slopes in the other.
In particular
\[
 S=\lim_{c\to\infty}(c-A(c))
   =R_1-R_2+R_3-\cdots=-\inf_{t\ge0}W_t
\]
has exponential law of rate $2\delta$ by the exit formula.
Negative drift reflects the curve to $c-A(c)$. The eventual slope,
or perpetual switching for zero drift, identifies the sign class.

\begin{theorem}[Finite information in the whole limiting curve]
\label{thm:bias-info}
For $\delta,\eta>0$ the laws $P_\delta,P_\eta$ are equivalent.
With $f(u)=u/\sinh u$ and $f(0)=1$ their likelihood ratio is
\begin{equation}\label{eq:bias-likelihood}
 \frac{dP_\delta}{dP_\eta}
 =\frac{\delta}{\eta}\exp(-(\delta-\eta)S)
   \prod_{j\ge1}\frac{f(\delta R_j)}{f(\eta R_j)} .
\end{equation}
The sequence of all switch ranges is minimal sufficient up to null
sets. The Fisher information about $\delta$ in one curve is
\[
 \boxed{\quad \mathcal I(\delta)=\frac{\zeta(3)+1/6}{\delta^2} .\quad}
\]
The terminal offset $S$ alone gives $1/\delta^2$.
\end{theorem}

\begin{proof}
Tanr\'e and Vallois give the joint density of the first $n$ ranges
and the mean counting measure \cite[Eqs.~(2.3), (2.5)]{TV}.
In our notation the latter is
\[
 \nu_\eta(dx)=\eta^2 x\,(\sinh(\eta x))^{-2}\,dx .
\]
Consequently $\sum_j R_j^2<\infty$ almost surely and the log of the
displayed product converges absolutely. To see how the infinite
likelihood follows, put
\[
 g_\pm(u)=\frac{\exp(\pm 2u)-1\mp2u}{\sinh^2 u},\qquad
 g_\pm(0)=2 .
\]
Dividing the two finite densities gives
\[
 \frac{\delta}{\eta}
 \exp\left((\delta-\eta)\sum_{j<n}(-1)^jR_j\right)
 \prod_{j<n}\frac{f(\delta R_j)}{f(\eta R_j)}
 \frac{g_{(-1)^n}(\delta R_n)}{g_{(-1)^n}(\eta R_n)} .
\]
The last quotient tends to one. For $\delta\ge\eta$ it is bounded
since $g_+(u)\to4$ and $g_-(u)\sim8u\exp(-2u)$ at infinity. Also,
the alternating partial sum is nonpositive and $f$ decreases on
the positive axis. Dominated convergence under $P_\eta$ therefore
proves \eqref{eq:bias-likelihood} on cylinders, hence on the entire
sequence. The limit is strictly positive, so inversion covers the
other ordering. In particular $dP_\delta/dP_\eta\le\delta/\eta$
when $\delta\ge\eta$.

\topic{Minimality from two sequences of drift comparisons.}
Fix any positive reference drift $b$ and put $L_x=dP_x/dP_b$.
We use the likelihood factorization criterion for sufficiency.
It suffices to recover the turns from the pairs $L_x,L_{2x}$
at $x=1/(n+1)$, $n=0,1,\dots$. For any fixed choices of the versions, the identities for this countable
list hold outside one null set. The identity $f(u)/f(2u)=\cosh u$
gives
\[
 2L_x/L_{2x}=G(x),\qquad
 G(z)=\exp(zS)\prod_{j\ge1}\cosh(zR_j).
\]
On each compact disk the tail satisfies
$|\cosh(zR_j)-1|\le |zR_j|^2$. Square summability gives local
uniform convergence and the product is nonzero wherever no factor
vanishes. Thus $G$ is entire. The samples accumulate at zero and
determine $G$. Its nearest zero on the positive imaginary axis is
$i\pi/(2R_1)$. Cancel that factor at the positive sample points
and repeat, recovering each $R_j$. With these factors known, a
single positive evaluation also determines $S$.

For measurability, the pairs of a real number and a strictly
decreasing positive square-summable sequence form a Borel set.
The map sending this pair to the samples of $G$ is Borel by finite
products and limits. Its injectivity gives a Borel inverse on its
image. Every statistic through which all the likelihoods factor
therefore recovers the turns almost surely. Conversely the turns
give $S$ by the alternating sum above and every likelihood by
\eqref{eq:bias-likelihood}. This proves minimality.

\topic{Information.}
On any compact parameter interval in $(0,\infty)$ choose a reference
$\eta$ below it. With $H=S+\sum_j\min(R_j^2,R_j)$ the likelihood
is bounded by $C\exp(-a_0H)$ for some $a_0>0$, while the first two
derivatives of its logarithm are bounded in absolute value by
$C(1+H)$. Indeed $\log f(\delta x)-\log f(\eta x)$ is negative for
$x>0$, of order $-x^2$ near zero and $-x$ at infinity, uniformly on
the interval. The derivative bounds follow from
$\partial_\delta\log f(\delta x)=1/\delta-x\coth(\delta x)$ and its
derivative. These bounds allow two differentiations of the integral
of the likelihood and differentiation of its square root in $L^2$.
This last conclusion holds for any positive reference drift $b$.
Multiplication by $\sqrt{dP_\eta/dP_b}$ is an isometry from
$L^2(P_\eta)$ to $L^2(P_b)$ and takes each square root to its
counterpart. Thus four times the squared norm of the derivative
equals the information for every such reference.
The information is the expected negative second log derivative, so
the mean counting measure gives
\[
 \delta^2\mathcal I(\delta)
 =1+\int_0^\infty x h(x)\bigl(1-x^2h(x)\bigr)\,dx,\qquad
 h(x)=(\sinh x)^{-2}.
\]
Since $h''=4h+6h^2$, integration by parts on $[a,\infty)$ gives
\[
 \int_a^\infty xh(x)(1-x^2h(x))\,dx
 =\frac{a^3 h'(a)-3a^2h(a)}6+
    \frac23\int_a^\infty x^3 h(x)\,dx.
\]
The boundary term tends to $-5/6$. The expansion
$h(x)=4\sum_{k\ge1} k\exp(-2kx)$ makes the second term tend to
$\sum_{k\ge1}k^{-3}=\zeta(3)$. The exponential density of $S$ gives
its separate information.
\end{proof}

\topic{Equivalence directly from stopped windows.}
We give another proof that the positive-drift experiments are equivalent.
It uses neither the counting intensity of the turns nor the decomposition
at the ultimate minimum. Write $V_c=W_{\tau_c}$ for the location at the
first attainment of range $c$. At any deterministic $c>0$ its sign
is read from the upper curve by the incoming slope. Apply the Gaussian
shift on deterministic time intervals and stop on the event that
$\tau_c$ is reached by the interval's end. Exhaustion and the unit mass
of the stopped tilt identify the law of the actual drifted path on
the stopped history. Conditioning on the upper curve through $c$ now
gives the following version, under the centered law, of its finite-window
density at drift $x>0$, divided by $x$.
\[
 \mathcal L_c(x)=
   \frac{2c\exp\{x(V_c-c)\}}{1-\exp(-2xc)}
   \prod_{0<r<c:\,r\ {\rm a\ turn}} f(xr),
 \qquad f(u)=u/\sinh u .
\]
Here $V_c\le c$. The factor from the deterministic terminal range
is included in the prefactor. The product is well defined by the
centered finite-window square-summability result.

In addition to decreasing in $x$, $\mathcal L_c(x)$ satisfies
\[
 \mathcal L_c(z)^2\le \mathcal L_c(x)\mathcal L_c(y),\qquad x,y,z>0,\qquad 2z^2=x^2+y^2.
\]
Indeed the Euler factors $(1+x^2r^2/(\pi k)^2)^{-1}$ have this
property by arithmetic and geometric means. The exponential does too,
since $2z\ge x+y$. With $D(x)=1-\exp(-2xc)$ one has
$D(x)D(y)\le D((x+y)/2)^2\le D(z)^2$ by expanding the square.

For every finite-window event $E$ we therefore have
\[
 P_y(E)\le(y/x)P_x(E)\quad(y\ge x),\qquad
 2b P_z(E)/z\le P_x(E)/x+b^2/y\quad(b\in\mathbb R)
\]
by integration, since $2b\mathcal L_c(z)\le \mathcal L_c(x)+b^2\mathcal L_c(y)$.
Both inequalities extend to every event of the full curve by approximation
in symmetric difference for the sum of the measures occurring in each inequality.
Indeed the union of the finite-window sigma fields is an algebra generating
that of the curve. Taking $b=yP_z(E)/z$ gives
\[
 y\bigl(P_z(E)/z\bigr)^2\le P_x(E)/x.
\]
A null event at $x$ is thus null at $4x/5$, using $y=\sqrt7\,x/5$.
Iteration and the first inequality give nullity at every positive drift.
This proves mutual absolute continuity and the claimed domination.

\topic{From a single occupied interval to the mean count.}
Use the incoming mark at each end, so that an interval $[c,d)$ owns
a turn at $c$ but excludes a turn at $d$. Let $0<c<d$ and write
$N[c,d)$ for the number of turns there. For drift $x>0$ we claim
\[
 \mathbb P_x\{N[c,d)>0\}=xc\big(\coth(xc)-\coth(xd)\big).
\]
To see this, let $B$ be the event of no turn in $[c,d)$ and put
$D(r)=1-e^{-2xr}$. Under zero drift, $B$ has conditional probability
$c/d$ given the full stopped history at $c$, by the centered count law.
On $B$, the turn products in $\mathcal L_c(x)$ and $\mathcal L_d(x)$ agree. If the
incoming mark at $c$ is upper, $V_d-V_c=d-c$.
If it is lower, $V_d-V_c=-(d-c)$. Consequently on $B$,
\[
 \mathcal L_d(x)=\frac d c\frac{D(c)}{D(d)} \mathcal L_c(x)
 \bigl(1-D(d-c)\mathbf 1_{\{\mathrm{lower\ at\ }c\}}\bigr).
\]
The event $B$ is read from the turns below $d$ by checking whether
the largest of them is below $c$. Integrating on $B$ and using the probability $p_-(c)$ from Theorem~\ref{thm:onebit} for the lower mark gives
\[
 \mathbb P_x(B)=\frac{D(c)}{D(d)}\bigl(1-D(d-c)p_-(c)\bigr).
\]
Substitution gives the claimed identity for the complement.

Now put $H(r)=x\coth(xr)$ and use uniform partitions of $[c,d)$.
The sum of the occupied-cell indicators never exceeds $N[c,d)$.
It eventually equals this count on each locally finite path.
Its expectation is exactly the sum of $u(H(u)-H(v))$ over cells
$[u,v)$. Since $-H'(r)=x^2/\sinh^2(xr)$, the difference between
$\int_c^d r(-H'(r))\,dr$ and this sum lies between zero and the
mesh width times $H(c)-H(d)$. Fatou gives integrability of the count,
then dominated convergence gives
\[
 \mathbb E_x N[c,d)=\int_c^d\frac{x^2 r}{\sinh^2(xr)}\,dr.
\]

\topic{A likelihood limit.}
The finite-window ratios $y\mathcal L_c(y)/(x\mathcal L_c(x))$ are versions of the
conditional expectations under $P_x$ of $dP_y/dP_x$ given the curve
through $c$. The integer windows exhaust the full curve. Thus for
each pair of positive drifts these ratios converge $P_x$-almost surely
as $c$ tends to infinity through the positive integers, with limit
$dP_y/dP_x>0$.

\topic{Doubling identifies the terminal regime.}
Let $R_c$ be the largest turn strictly below $c$. All integer windows
simultaneously have strictly decreasing, positive, square-summable
enumerations of their turns under drift $x$, by absolute continuity
on each stopped history. The elementary identity
$f(2u)/f(u)=1/\cosh u$ gives
\[
  \exp\{x(c-V_c)\}\cosh(xR_c)\mathcal L_c(2x)\le \mathcal L_c(x).
\]
The ratio $2\mathcal L_c(2x)/\mathcal L_c(x)$ tends to a strictly positive limit, so
both $c-V_c$ and $R_c$ stay bounded along the integer windows.
The latter bound excludes all switches above a finite random level,
because each turn occurs in some integer window. The former bound
forces eventual upper attainment, since a lower record is nonpositive.
Consequently $A(c)=c-S$ on the final leg, with
$S=-\inf_{t\ge0}W_t$. Indeed the lower record stays constant there,
and range times exhaust physical time by boundedness of continuous
paths on compact intervals. All turns now lie in one integer window,
so their squared ranges sum to a finite value. In the likelihood
ratio the factor $D(x)/D(y)$ tends to one and all remaining factors
stabilize. We obtain
\[
  \frac{dP_y}{dP_x}
    =\frac yx\exp\{-(y-x)S\}
       \prod_{r:\,r\ {\rm a\ turn}}\frac{f(yr)}{f(xr)} .
\]
Here the product over the set of turns converges independently of
ordering, by division of the two positive convergent Euler products.

\topic{A check from the switch rates.}
Write $x=\delta c$, $b=\coth x$ and $p=(1+b-xh(x))/2$. By the
one-bit calculation $p$ is the probability of upper expansion.
For a jump out of the upper or lower state the respective log-rate
derivatives with respect to $\log\delta$, at fixed range, are
$1-x(b+1)$ and $1-x(b-1)$. Multiplying their squares by the expected
jump counts per unit $x$ gives
\[
 H(x)=p(b-1)(1-x(b+1))^2+(1-p)(b+1)(1-x(b-1))^2 .
\]
This local computation can be checked on any closed subinterval
of positive ranges. On a small range increment of length $dc$ the
conditional probability of one jump is $q_\pm(c)\,dc+O(dc^2)$,
and of two or more is $O(dc^2)$, uniformly on that interval.
The no-jump log-probability derivative is $O(dc)$, and successive
conditional scores are orthogonal since their conditional means vanish.
The initial state contributes separately. Its Bernoulli information
tends to zero as the starting range decreases to zero, since
$p=1/2+O(x)$ and $x p'(x)=O(x)$ there.

The agreement with the preceding likelihood calculation is exact.
Using $b^2=1+h$ and $h'=-2bh$ gives
\[
 H(x)-xh(x)(1-x^2h(x))=-\frac{d}{dx}\bigl(x^2h(x)\bigr).
\]
The endpoint values of $x^2h(x)$ are one and zero. The additional
one in the curvature calculation is precisely this boundary term.
Both integrals therefore give $\zeta(3)+1/6$ on the log-drift scale.

\subsection{How much elapsed time does the curve retain?}

Let $\rho$ be the time of the ultimate minimum of $W$ for
$\delta>0$. This is a retrospective time. One cannot recognize it
as it occurs. The path through $\rho$ determines the entire curve
since after $\rho$ the range grows only at the upper end.
Tanr\'e and Vallois give a decomposition of the path conditional
on successive extrema \cite[Theorem~2.4]{TV}. The likelihood gives
a short route to the conditional law of the total time.

\begin{corollary}[Time of the ultimate minimum]\label{cor:bias-time}
Given the curve under drift $\delta>0$, $\rho$ has the law of
a sum of conditionally independent exponential variables
\[
 \rho\ \big|\ A\ \stackrel{\rm law}{=}
 \sum_{j,k\ge1} E_{jk},\qquad
 \operatorname{rate}(E_{jk}\mid A)
 =\tfrac12\left(\delta^2+\frac{\pi^2k^2}{R_j^2}\right).
\]
The Brownian path through $\rho$ has Fisher information
$3/(2\delta^2)$. The curve retains a fraction
$\tfrac23(\zeta(3)+1/6)$, about $91.25\%$, and
\[
 \E_\delta\big[\Var_\delta(\rho\mid A)\big]
 =\frac{4/3-\zeta(3)}{\delta^4}.
\]
\end{corollary}

\begin{proof}
Use the decomposition at the minimum \cite[Proposition~3.1]{TV}.
Conditional on $S=s$, the initial path through $\rho$ has the law
of Brownian motion of drift $-\delta$ until first hitting $-s$.
For $\gamma\ge\delta$ the likelihood ratio of drift $-\gamma$
to $-\delta$ at this hit is
$\exp((\gamma-\delta)s-(\gamma^2-\delta^2)\rho/2)$.
The stopped exponential martingale is bounded by
$\exp((\gamma-\delta)s)$ for fixed $s$. Multiplying by the
ratio of the exponential densities of $S$ gives the path likelihood
\[
 \frac{\gamma}{\delta}
 \exp\left(-(\gamma-\delta)S-\tfrac12(\gamma^2-\delta^2)\rho\right).
\]
Condition on $A$ and compare with \eqref{eq:bias-likelihood}.
For $\lambda\ge0$, $\gamma=\sqrt{\delta^2+2\lambda}$, this gives
\[
 \E_\delta[\exp(-\lambda\rho)\mid A]
 =\prod_{j\ge1}\frac{f(\gamma R_j)}{f(\delta R_j)}
 =\prod_{j,k\ge1}\left(1+\frac{2\lambda}
 {\delta^2+\pi^2 k^2/R_j^2}\right)^{-1}.
\]
The last equality uses Euler's product for $\sinh$. Square summability
of the ranges ensures the exponential sum has finite conditional
mean. Taking rational $\lambda$ and then using continuity proves
the conditional law.

The hit has mean $s/\delta$ given $S=s$, for example by
differentiating the conditional likelihood identity at
$\gamma=\delta$ from the right. Hence $\E_\delta\rho=1/(2\delta^2)$.
The path score is $1/\delta-S-\delta\rho$ and the expected
negative second derivative of the log likelihood is
$1/\delta^2+\E_\delta\rho$. These differentiations and conditioning
of the score are justified by using a fixed reference drift below
the parameter interval, so the path likelihood decays exponentially
in both $S$ and $\rho$. The curve score is the conditional mean
of the path score. By conditional variance decomposition the loss
of information is $\delta^2\E_\delta[\Var_\delta(\rho\mid A)]$,
giving the formula.
\end{proof}

\topic{Conditional time of the minimum from the stopped windows.}
Write $T_c$ for the earlier first-attained extremum of the path at the
range stopping time $\tau_c$. For $s,t>0$, the centered joint transform
given the curve through $c$ is
\[
 \mathbb E_0[\exp\{-sT_c-t\tau_c\}\mid A|_{(0,c]}]
 = f(\sqrt{2t}\,c)\prod_{0<r<c:\,r\ {\rm a\ turn}} f(\sqrt{2(s+t)}\,r).
\]
At $t=x^2/2$ the drift tilt multiplies the discounted integrand by
$\exp(xV_c)$, a curve observable. Dividing by the centered conditional
expectation of the tilt cancels this observable and the deterministic
terminal factor. Under drift $x>0$ the conditional transform of $T_c$
is therefore
\[
 \prod_{0<r<c:\,r\ {\rm a\ turn}}
    \frac{f(\sqrt{x^2+2s}\,r)}{f(xr)} .
\]
Along integer windows the earlier time is eventually the time of the
first ultimate minimum, and the products eventually include all turns.
Test on any bounded-window curve event and use bounded convergence, then
extend from this algebra to all curve events. This proves the conditional
transform of the ultimate time. In the log product each original mean
$a=2r^2/(\pi k)^2$, $k\ge1$, changes to $a/(1+x^2a/2)$. The new means are
summable by comparison with the old ones. Thus their reciprocals are exactly
the rates $(x^2+\pi^2 k^2/r^2)/2$.

\topic{Identifying the law.}
For completeness, realize the candidate conditional time as
$\sum_{r,k}a_{r,k}Z_{r,k}$, where the $Z_{r,k}$ are independent
unit-rate exponentials and the coefficients are the shifted means above.
The random variables are independent here on the auxiliary product space
for a fixed curve. Nonnegativity, unit mean, Tonelli's theorem and
summability give almost sure convergence. Independence gives the finite
Laplace products, which pass to the limit by bounded convergence. The
regular conditional law of the actual time is supported on $[0,\infty)$.
Take all positive integer Laplace arguments on one common event of
probability one. After applying $u\mapsto e^{-u}$, the conditional law
and the auxiliary law thus agree on all moments on $[0,1]$, including
mass. Polynomial approximation identifies the laws on that interval,
and injectivity identifies the original laws.

\topic{Information from the curve and one retrospective time.}
Here is a derivation of the information in $(A,\rho)$ without assuming
a path decomposition at the minimum. Use $x>0$ for the drift and
$P_x$ for the law of the curve. For $0\le t\le c$ the stopped-window
formula gives
\[
 \Pr_x\{c-A(c)<t\}=\frac{1-e^{-2xt}}{1-e^{-2xc}} .
\]
Along integer ranges $c$ this offset eventually equals
$S=-\inf W$, almost surely. Thus $S$ is observed and has exponential
law of rate $2x$. For $s,t\ge0$ put $z=\sqrt{x^2+2s}$. The conditional
transform of $\rho$ and the likelihood on the full curve give
\[
 \mathbb E_x[e^{-s\rho}\mid A]
 =\frac{x}{z}e^{(z-x)S}\frac{dP_z}{dP_x}(A).
\]
Consequently for every curve event $E$,
\[
 \mathbb E_x[\mathbf1_E e^{-s\rho-tS}]
 =\frac{x}{z}\mathbb E_z[\mathbf1_E e^{(z-x-t)S}].
\]
The last expectation is finite since $z-x-t<2z$.
Taking $E$ to be the whole space gives the joint transform
\[
 \mathbb E_x[e^{-s\rho-tS}]=\frac{2x}{x+\sqrt{x^2+2s}+t}.
\]
In particular $\mathbb E_x\rho=1/(2x^2)$ by nonnegative differences
at zero.

Let $Q_x$ denote the law of $(A,\rho)$. For $y\ge x$, compare the
identity on $E$ for $x$ with arguments $(s+(y^2-x^2)/2,y-x)$ and
for $y$ with arguments $(s,0)$. They use the same
$z=\sqrt{y^2+2s}$, giving
\[
 \mathbb E_x[\mathbf1_E Z_{xy}e^{-s\rho}]
 =\mathbb E_y[\mathbf1_E e^{-s\rho}],\qquad
 Z_{xy}=\frac yx\exp\!\left(-(y-x)S-\frac{y^2-x^2}{2}\rho\right).
\]
The weight is bounded by $y/x$. For each $E$, integer $s\ge0$
identify the two finite measures on $e^{-\rho}\in[0,1]$ by polynomial
approximation. Hence the measures agree on all rectangles and
$dQ_y/dQ_x=Z_{xy}$. Positivity gives the reverse ordering by inversion.

The score at $x$ is $1/x-D$, where $D=S+x\rho$. Both score moments
can be checked without interchanging derivatives and expectations.
Write $d_s(u)=(1-e^{-su})/s$ for $s>0$. From the joint transform,
\[
 F(s)=\mathbb E_x d_s(D)
 =\frac{1+2x/(x+\sqrt{x^2+2sx})}{x+\sqrt{x^2+2sx}+s}.
\]
This extends smoothly at zero with $F(0)=1/x$ and
$F'(0)=-5/(4x^2)$. Since $d_s(D)$ increases to $D$ as $s$ decreases
to zero and $d_s(D)^2=2(d_s(D)-d_{2s}(D))/s$,
\[
 \mathbb E_x D=1/x,\qquad
 \mathbb E_x D^2=\lim_{s\downarrow0}\frac{2(F(s)-F(2s))}{s}
 =\frac{5}{2x^2}.
\]
Equivalently, one may apply Fatou's lemma to the squares to prove
integrability first, then dominated convergence using $0\le d_s(D)\le D$.
Thus the score is centered and its second moment is $3/(2x^2)$.
This calculation concerns exactly $(A,\rho)$ and never stops a
martingale at $\rho$.

\topic{The path through the minimum.}
The same likelihood $Z_{xy}$ applies to the whole path through $\rho$.
Indeed it applies to $(S,\rho)$ alone by projection. At a deterministic
time $t\ge0$ put $W'_u=W_{t+u}-W_t$ and denote the depth and first
minimum time of this new path by $S'$ and $\rho'$. By independent
increments, the likelihood for the past through $t$ and the pair
$(S',\rho')$ is
\[
 \exp\!\left((y-x) W_t-\tfrac12(y^2-x^2)t\right)
 \frac yx \exp\!\left(-(y-x) S'-\tfrac12(y^2-x^2)\rho'\right).
\]
Now $\rho>t$ exactly when $S'>W_t-\min_{0\le u\le t}W_u$.
This strict inequality assigns ties to the earlier time. On this
event $S=S'-W_t$ and $\rho=t+\rho'$, so the display equals $Z_{xy}$.
This proves the change of measure on $\{\rho>t\}$ for every test
of the past and $(S,\rho)$.

To extend to any finite set of deterministic sample times, partition
according to the last of these times strictly preceding $\rho$.
On each piece take this last time as $t$. The remaining stopped
coordinates all equal $-S$ and the piece itself is specified by
$\rho$. If no sample time precedes $\rho$, use the pair $(S,\rho)$
alone. Hence the change of measure holds for all cylinder tests of
$(S,\rho,(W_{u\wedge\rho})_{u\ge0})$ and therefore for the entire
observation by a monotone class argument. Continuity determines the
stopped path from rational times. The terminal value gives $-S$ and
its first attainment gives $\rho$. Since the likelihood depends only
on $(S,\rho)$, the entire stopped path also has Fisher information
$3/(2x^2)$.

\topic{From occupancies to conditional variance.}
List the switches in decreasing order using the limit of the lists
truncated at successive integer ranges. Each coordinate eventually
stabilizes, almost surely, and is measurable. By Tonelli and uniqueness
of measures on half-open intervals bounded away from zero, for any
nonnegative Borel function $g$,
\[
 \E_\delta\sum_j g(R_j)=\int_0^\infty
    g(r)\frac{\delta^2 r}{\sinh^2(\delta r)}\,dr.
\]
Put $C_y=\sum_j[1-(yR_j)^2/\sinh^2(yR_j)]$ and
$D_y=\sum_j(1/y-R_j\coth(yR_j))$. For $u>0$,
$1\le u\coth u$ and $(u\coth u)^2=u^2+u^2/\sinh^2u\le1+u^2$.
Thus $0\le1-u^2/\sinh^2u\le u^2$ and $0\le u\coth u-1\le u^2$.
The first two log derivatives of the individual factors $f(yr)$ are
bounded in absolute value by $yr^2$ and $r^2$. Square summability
justifies termwise differentiation locally uniformly for $y>0$,
giving $D'_y=-C_y/y^2$. The intensity calculation above and the
integral evaluation in the proof of Theorem~\ref{thm:bias-info} give
$\E_\delta C_\delta=\zeta(3)-5/6$.

Differentiate the conditional transform
\[
 \E_\delta[e^{-(y^2-\delta^2)\rho/2}\mid A]
     =\prod_j f(yR_j)/f(\delta R_j)
\]
twice from the right at $y=\delta$. On $[\delta,L]$ the derivatives
inside the expectation are bounded by $L\rho$ and $L^2\rho^2+\rho$,
both integrable by the joint moment calculation. For either derivative
one can take a countable sequence of positive increments decreasing
to zero. Conditional expectations of the difference quotients converge
in $L^1$, so an almost surely convergent subsequence identifies the
pointwise derivative. This argument avoids a common exceptional set
indexed by uncountably many parameter values. It yields
\[
 D_\delta=-\delta\E_\delta[\rho\mid A],\qquad
 \delta^2\Var_\delta(\rho\mid A)=
     \E_\delta[\rho\mid A]-C_\delta/\delta^2 .
\]
In particular the derivative of the explicit curve log likelihood is
\[
 \frac1\delta-S+D_\delta
   =\E_\delta[1/\delta-S-\delta\rho\mid A].
\]
It is therefore observable up to null sets, centered and square
integrable. Using $\E_\delta\rho=1/(2\delta^2)$ gives
$\E_\delta\Var_\delta(\rho\mid A)=(4/3-\zeta(3))/\delta^4$.
The variance decomposition subtracts $\delta^2$ times this last
quantity from $3/(2\delta^2)$, yielding the same information
$(\zeta(3)+1/6)/\delta^2$ as the expected negative second derivative of the log likelihood.

\subsection{What survives finite resolution?}

For integers $L\ge3$ let $N=N_L\ge L^3$ be finite, $\alpha>0$ fixed
and known, and the log ratios $X_i=\log r_i$ independent with
\[
  \Prob_\delta(X_i=1)=\frac{1+\delta/L}{2},\qquad
  \Prob_\delta(X_i=-1)=\frac{1-\delta/L}{2},\qquad 1\le\delta\le2.
\]
Write $H_L(c)=(2L)^{-1}\log J_N(\exp(-cL))$ for this schedule.
The usual diffusive scaling of the partial sums gives the drifted
Brownian motion above, since the centered increments are bounded
with variances tending to one. We ask whether observing $H_L$ for
inference about $\delta$ can be replaced by observing $A$.

For experiments $U,V$ on this parameter interval define the directed
comparison error
\[
 d(U,V)=\inf_K\sup_\delta \|K U_\delta-V_\delta\|_{\rm TV},
 \qquad \|\mu-\nu\|_{\rm TV}=\sup_E|\mu(E)-\nu(E)| .
\]
Here $K$ ranges over randomized procedures taking a $U$ observation
to the observation space of $V$ without knowing $\delta$. Let $P$
denote observation of the entire limiting curve with its coordinate
sigma field. On continuous curves this is also the Borel sigma field
for uniform convergence on compact intervals. Consider two ways
to report finite precision curves.
\begin{itemize}
\item $Q_L$ reports one exact value $H_L(c)$ at a fixed $c\in[1,4]$.
\item $G_L$ reports $m_L=\lfloor L^{1/2}\rfloor$ values
\[
 Y_j=H_L(j/L^{1/4})+\rho_L Z_j,\qquad
 1\le j\le m_L,\quad \rho_L=L^{-1/2},
\]
where the $Z_j$ are independent standard normals independent of the
schedule. The errors here are added to the reported log precision.
\end{itemize}

\begin{theorem}[Two resolutions of the same response]\label{thm:bias-resolution}
Outside a countable set of choices of $c$,
\[
 d(P,Q_L)\longrightarrow1,\qquad d(Q_L,P)\longrightarrow0 .
\]
The noisy panels satisfy
\[
 d(P,G_L)\longrightarrow0,\qquad d(G_L,P)\longrightarrow0.
\]
\end{theorem}

\begin{proof}
\topic{Exact reading.}
By Section~\ref{sec:inverse} different finite binary schedules give
different rational functions of the displacement variance. Thus,
for each $L$, distinct schedules can agree at only finitely many
$c$'s. Take the union over $L$. Off that countable set the reading
recovers the schedule, giving the unbiased estimator
$\widehat\delta=L\sum_{i=0}^{N-1}X_i/N$ of variance at most $L^2/N$.
This argument only uses pairwise independence and the prescribed means.
Here is a comparison that works for any family $Q_L$ with estimates
taking values in $[1,2]$ and uniform mean-square error at most $b_L$.
Clipping the preceding estimate gives $b_L=L^2/N$.

Take $m$ drifts $\delta_i=1+i/m$, $0\le i<m$.
Let $E_i$ be the event that the estimate lies strictly within
$1/(2m)$ of $\delta_i$. The events are disjoint, and
$Q_{L,\delta_i}(E_i)\ge1-4m^2b_L$. By the likelihood bound,
$P_{\delta_i}\le2P_1$. Every simulator $K$ therefore satisfies
$\sum_i KP_{\delta_i}(E_i)\le2$, so
\[
 d(P,Q_L)\ge 1-4m^2 b_L-2/m.
\]
In the other direction the same likelihood bound gives
$P_x\ge(x/y)P_y$ for $1\le x\le y\le2$. Applying it to an
event and its complement gives
$\|P_x-P_y\|_{\rm TV}\le1-x/y\le y-x$.
Drawing a curve at the estimated drift is thus a measurable procedure
with total variation error at most $\sqrt{b_L}$ by Cauchy--Schwarz.
Let $L$ tend to infinity and then send $m$ to infinity. Both conclusions
for the exact reading already follow under $L^2/N\to0$.

\topic{Coupling on growing intervals.}
Put $u=\delta/L$, $d=(L/2)\log((1+u)/(1-u))$. Then
$\delta\le d$ and $(d-\delta)/d\le u^2$, by integrating
$(1-v^2)^{-1}$ from $0$ to $u$. Use $W_t=B_t+dt$ for this
coupling and denote its curve by $A_d$. Starting at $T_0=0$, let
$T_{j+1}$ be the first time after $T_j$ at which
$|W_t-W_{T_j}|=1/L$. Set
\[
 X_j=L(W_{T_{j+1}}-W_{T_j}),\quad 0\le j<N,\qquad
 S_j=\sum_{i=0}^{j-1}X_i=LW_{T_j},\quad 0\le j\le N .
\]
The $T_j$ are stopping times by continuity and adaptedness of
$W_t-W_{t\wedge T_j}$. Each is finite since the range is
unbounded. The signs have exactly the required joint law.
For each prefix $E=\{X_i=\xi_i,\ 0\le i<j\}$ put
$z=L^{-1}\sum_{i<j}\xi_i$. Its mass at drift $-d$ equals
$\exp(-2dz)$ times its mass at drift $d$.
This follows from the two stopped path densities
$\exp(\pm d W_{T_j}-d^2T_j/2)$ relative to drift zero.
Stopping is justified by $|W_{t\wedge T_j}|\le j/L$ and bounded
convergence. If the next up and down extensions of $E$ have masses $x,y$ at drift
$d$, summing their masses at drift $-d$ gives
\[
 e^{-2d/L}x+e^{2d/L}y=x+y,\qquad x=(1+u)(x+y)/2 .
\]
Iteration proves the product law without conditioning on a
zero-probability prefix.

Let $1\le M\le N$ and $CL\le M/(2L)$. Since
$\E S_M=M\delta/L$ and $\Var S_M\le M$,
$\Prob(S_M<CL)\le4L^2/M$. On the complementary event,
simultaneously for $0<c\le C$,
\begin{equation}\label{eq:bias-coupling}
 |H_L(c)-A_d(c)|\le\frac{4+\log(2M(1+\alpha)^2)}{2L}.
\end{equation}
Indeed the first range hit $\tau_c$ lies in $[T_{k-1},T_k]$
for some $1\le k\le M$. Write $b=LA_d(c)$, $a=b-cL$.
All $S_i$, $0\le i\le k$, belong to $[a-2,b+2]$ and each
extremum $a,b$ lies within two of some $S_i$, $1\le i\le k$.
This includes an extremum attained at time zero, since on
$[T_{i-1},T_i]$ one has $|LW_t-S_i|\le2$.

With $D=k(1+\alpha)^2$, the sums $W=W_{0k}$ and $R=R_{0k}$
therefore satisfy
\[
 e^{2(b-2)}\le W\le D e^{2(b+2)},\qquad
 e^{-2(a+2)}\le R\le D e^{-2(a-2)}.
\]
At $s=cL$ we have
\[
 \frac{W}{1+e^{-2s}RW}\le\mathcal J_N(s)\le W+e^{2s}/R .
\]
The lower bound follows from \eqref{eq:micro-peak} and
Cauchy--Schwarz. The upper bound interpolates from one to zero
in $R_{0i}$ through index $k$ and stays zero thereafter.
Substitution gives \eqref{eq:bias-coupling}.

\topic{Noisy readings.}
Write $\widetilde G_L$ for the ideal noisy panel on $A$.
For $m$ levels in $(0,C]$ and common standard deviation $\rho>0$,
the conditional Gaussian shift costs at most the Euclidean
distance of the means divided by $2\rho$ in total variation.
Changing the ideal drift from $d$ back to $\delta$ costs at most
$(d-\delta)/d$, since \eqref{eq:bias-likelihood} gives
$P_d\le(d/\delta)P_\delta$. Thus
\[
 \|G_{L,\delta}-\widetilde G_{L,\delta}\|_{\rm TV}
 \le \frac{4L^2}{M}
 +\frac{\sqrt m\,[4+\log(2M(1+\alpha)^2)]}{4\rho L}
 +\frac4{L^2}.
\]
With $M=L^3$, $C=L^{1/4}$ and the stated $m_L,\rho_L$, this
is $O(L^{-1/4}\log L)$ uniformly. We can generate
$\widetilde G_L$ from $P$ directly.

For the converse take a finite partition $\mathcal D$ of the curve
space by thresholds on finitely many positive rational evaluations.
Choose thresholds outside the countable sets of atoms of the
corresponding marginals under $P_1$. For any $\epsilon>0$ we can
choose this one partition so that, with $p_\delta=dP_\delta/dP_1$,
\[
 \sup_\delta\mathbb E_1|p_\delta-\mathbb E_1[p_\delta\mid\mathcal D]|
 <\epsilon .
\]
Indeed total variation continuity gives a finite $L^1(P_1)$ net
of likelihoods. The threshold events generate the curve sigma field
up to completion since the curves are continuous and the permitted
thresholds are dense. Finite simple functions from this algebra are
dense. Approximate the net, refine the partitions and use the $L^1$
contraction of conditional expectation.

Given the correct cell, draw a curve from $P_1$ restricted to that
cell and normalized. On null cells draw from $P_1$ itself. The resulting
law has density $\mathbb E_1[p_\delta\mid\mathcal D]$. Estimate the
cell from the nearest noisy readings for each prescribed evaluation.
Under $P_1$ the probability of any misclassification tends to zero
by the unit Lipschitz bound, shrinking grid spacing, increasing range,
vanishing noise and the choice of thresholds. Under every other drift
it is at most twice as large by domination. The same finite procedure
applied to $G_L$ costs at most the preceding total variation error.
Since $\epsilon$ is arbitrary this proves the reverse limit.
\end{proof}

\subsection{Predicting the time from the switch locations}
\label{sec:predict}

Two Brownian paths can have the same sequence of growing endpoints and
different times of arrival. How much of the variation in the recording
lengths of Section~\ref{sec:depth} can the limiting response explain?
We answer this question at a fixed range $C>0$. The argument uses a
likelihood observed up to $C$. The underlying path decompositions have
precedents in the marked range decomposition of Vallois \cite{Vallois}
and in Tanr\'e and Vallois \cite[Theorem~2.4 and
Propositions~4.1--4.2]{TV}.

Let $\mathcal G_C$ be generated by the curve $A(c)$ for $0<c\le C$.
Write $\mathcal R_C$ for the set of switch ranges strictly below $C$ and
$Q_C=\sum_{r\in\mathcal R_C}r^2$. Put $U_C$ equal to the earlier of
the times of the maximum and minimum up to $\tau_C$ and $\xi_C$ equal
to the time of the maximum. The later time is $\tau_C$.

\begin{theorem}[What the limiting curve predicts]\label{thm:predict}
At zero drift the least mean-square predictors given $\mathcal G_C$ are
\[
 \begin{array}{c|ccc}
 X&\tau_C&U_C&\xi_C\\ \hline
 \E[X\mid\mathcal G_C]& (C^2+Q_C)/3 & Q_C/3 & (I(C)C^2+Q_C)/3\\[2pt]
 \Var(\E[X\mid\mathcal G_C])/\Var(X)& 1/3&5/7&5/8
 \end{array}
\]
In particular the conditional mean of the time between the two extrema
is always $C^2/3$.
\end{theorem}

\begin{proof}
For drifts $\gamma,\delta$ with $|\gamma|\ge|\delta|$ set
$F(r)=f(\gamma r)/f(\delta r)$ with $f(x)=x/\sinh x$, $f(0)=1$.
Write $Y=2I-1$ and $w_c=A(c)-c(1-I(c))$. At any deterministic
positive level $c$ we have $w_c=W_{\tau_c}$ almost surely.
Let $P_\delta^C$ denote the law restricted to $\mathcal G_C$. We claim
\begin{equation}\label{eq:finite-like}
 \frac{dP_\gamma^C}{dP_\delta^C}
 =\exp((\gamma-\delta)w_C)\,F(C)\prod_{r\in\mathcal R_C}F(r).
\end{equation}
In particular one must include the deterministic right endpoint.

First observe only the orientations on $[a,C]$ for $0<a<C$.
The rates under drift $\delta$ are
$q_y^\delta(c)=\delta\coth(\delta c)-\delta y$, interpreted as
$1/c$ at zero. The likelihood is the initial state probability ratio,
times the ratios of the rates at turns, times the exponential of the
negative integrated rate difference. At a turn $r$ the rate ratio is
$F(r)\exp(-(\gamma-\delta)rY(r-))$. Between turns the negative rate
difference is $(\log F)' +(\gamma-\delta)Y$. Since $w$ has derivative
$Y$ between turns and jump $-rY(r-)$ at a turn, we obtain
\[
 \frac{P_\gamma(Y(a))}{P_\delta(Y(a))}
 \exp((\gamma-\delta)(w_C-w_a))\,
 \frac{F(C)}{F(a)}\prod_{a<r<C,\ r\in\mathcal R_C}F(r),
\]
where the first factor means the ratio of the probabilities of the
observed sign. Both signs have limiting probability $1/2$ at zero.
The centered Poisson intensity $dr/r$ gives $Q_C<\infty$ almost surely.
This persists for every drift by equivalence of the stopped laws,
first on $\{\tau_C\le n\}$ and then by exhaustion. Thus the product
converges to a positive value since $\log F(r)=O(r^2)$ at zero.
Also $F\le1$ and $|w_c|\le c$. As $a$ decreases to zero along a
sequence, bounded convergence against events in the increasing fields
proves \eqref{eq:finite-like}. They generate $\mathcal G_C$ up to null
sets since integrating the slopes from zero recovers $A$.

Now take $\gamma=\sqrt{\delta^2+2\lambda}$ for $\lambda\ge0$.
The path likelihood stopped at $\tau_C$ is
$\exp((\gamma-\delta)W_{\tau_C}-\lambda\tau_C)$ by the bounded stopped
exponential martingale. Taking conditional expectations and cancelling
the observed exponential gives
\begin{equation}\label{eq:conditional-time}
 \E_\delta[\exp(-\lambda\tau_C)\mid\mathcal G_C]
   = F(C)\prod_{r\in\mathcal R_C} F(r).
\end{equation}

\topic{The other extremum.}
Almost surely there is a largest turn $R_*<C$. The endpoint that
ceases expanding there is the earlier final extremum. Its first
attainment occurs at $\tau_{R_*}$, before the return to the opposite
endpoint at the same range. Indeed a level reached by the incoming
expansion becomes that fixed endpoint throughout the outgoing expansion.
Uniqueness follows from the rational-horizon argument in
Section~\ref{sec:depth}. Hence $U_C=\tau_{R_*}$.

For deterministic $q\in(0,C)$ the strong Markov property at $\tau_q$
gives
$\E_\delta[\exp(-\lambda\tau_q)\mid\mathcal G_C]
=\E_\delta[\exp(-\lambda\tau_q)\mid\mathcal G_q]$.
The current interval and active endpoint, both visible from
$\mathcal G_q$, suffice to generate the subsequent range curve using
fresh increments. Choose dyadic subdivisions of $[0,C]$ and approximate
$R_*$ by the largest grid point strictly below it. Apply the deterministic
identity at every positive grid point before selecting a point using
$\mathcal G_C$ (use time zero at the zero grid point).
By continuity of the range, its first hitting time is left-continuous
in the level. Taking limits by bounded convergence gives
\[
 \E_\delta[\exp(-\lambda U_C)\mid\mathcal G_C]
    =\prod_{r\in\mathcal R_C} F(r).
\]
The factor at the grid endpoint tends to $F(R_*)$, and the product over
earlier turns supplies all the remaining factors. This avoids treating
$R_*$ as an adapted choice of range.

At zero drift $\log F(r)=-\lambda r^2/3+O(\lambda^2 r^4)$ uniformly
through $C$ as $\lambda\downarrow0$. Square summability and conditional
monotone convergence of $(1-e^{-\lambda X})/\lambda$ give the first
two predictions. The third selects between them according to $I(C)$.
By reflection this bit is fair and independent of the turn set.
Poisson integration yields $\E Q_C=C^2/2$ and $\Var Q_C=C^4/4$.

From \eqref{eq:times} and scaling, $\E\tau_C^2=C^4/3$.
By Corollary~\ref{cor:opposite} and its proof,
$\E U_C^2=\E\tau_C^2/5$. Reflection gives an equal mixture for $\xi_C$.
Subtracting squared means gives respective variances
$C^4/12,7C^4/180,4C^4/45$. The variance of each of the first two
predictors is $C^4/36$ and that of the third is $C^4/18$.
Division proves the claim. Conditional expectation minimizes mean
squared loss by orthogonality.
\end{proof}

\topic{Why first attainment matters.}
There is a stronger statement about the terminal delay. Write $F_\lambda$
for the factor in \eqref{eq:conditional-time}. At a deterministic level
$q<C$, given $\mathcal G_q$ the past duration and the pair consisting of
the future curve and the additional duration are independent, by the
strong Markov argument above. Conditioning further on the future curve
preserves independence of the two durations. Thus the transform of the
additional duration given $\mathcal G_C$ is the quotient of the completion
and first-attainment transforms at $C$ and $q$. Taking the same countable
grid limit from below at $R_*$ gives, for $s,t\ge0$,
\[
 \E_\delta[\exp(-sU_C-t(\tau_C-U_C))\mid\mathcal G_C]
 = F_t(C)\prod_{r\in\mathcal R_C} F_s(r).
\]
Consequently $\tau_C-U_C$ is independent of the curve and the earlier
time jointly. Merely knowing the two marginal transforms would not
justify this step. Using the time when the range first \emph{exceeds}
the selected switch level instead of first attaining it would include
the intervening plateau in the earlier time.

\topic{A discrete check including ties.}
Take a simple symmetric walk stopped the first time its integer range
is $m\ge1$. Record the sign of the extending endpoint at each new range.
Use first visits for the extremum times. Let $B_j$ indicate a change of
sign from range $j$ to $j+1$, and set $g(j)=j(j+2)/3$.
Given the signs, the expected completion time and earlier extremum time
are exactly
\[
 g(m)+\sum_{j=1}^{m-1} B_jg(j),\qquad \sum_{j=1}^{m-1}B_jg(j).
\]
Indeed each extension from $j$ is an exit from an interval of length
$N=j+2$ starting one step from an endpoint. For a walk starting at $i$,
let $p_i$ be the right exit probability and $v_i$ the mean exit time
weighted by the indicator of right exit. Both are finite by a geometric
bound in blocks of $N$ steps. The interior equations are
\[
 2p_i=p_{i-1}+p_{i+1},\qquad
 2v_i=v_{i-1}+v_{i+1}+2p_i.
\]
The boundary values are $(0,1)$ for $p$ and $(0,0)$ for $v$.
The unique solutions are $p_i=i/N$ and $v_i=p_i(N^2-i^2)/3$.
By reflection use $i=1$ for a change and $i=j+1$ otherwise.

The conditional delay $v_i/p_i$ is therefore
$g(j+1)-g(j)+B_jg(j)$. By the strong Markov property and reflection
the successive pairs of delay and change indicator are independent
of one another and of the first sign. Summing the delays, including
the first step, telescopes to the first formula. Stop that sum just
before the last change to obtain the second. With no changes the
earlier extremum was the starting point. Thus the discrete analogue
of a squared switch range has the exact correction $j^2+2j$.

\clearpage
The next table gives the fraction of squared loss saved over using the
unconditional mean, in the order of Theorem~\ref{thm:predict}.
We evaluated the finite moments by rational arithmetic. At range $j$
the change probability is $1/(j+2)$. For exit from $[0,N]$ starting at
$i$, put $a=i(N-i)$. The mean and second moment are $a$ and
$a(N^2-2+a)/3$, by the two first-step equations. The earlier time
is replaced by the previous completion time at a change and otherwise
is retained. These recursions and the independent change indicators
give both the total variances and the variances of the predictions.
\begin{center}\small
\begin{tabular}{rrrr}
\toprule
Range & Completion & Earlier extremum & Maximum\\
\midrule
8    & 0.24444 & 0.70213 & 0.60849\\
64   & 0.31987 & 0.71041 & 0.62088\\
4096 & 0.33312 & 0.71422 & 0.62493\\
Brownian & $1/3$ & $5/7$ & $5/8$\\
\bottomrule
\end{tabular}
\end{center}
For an independent check of the recursion we simulated 65,536 walks at
each of ranges 8, 16, 32 and 64, with no time cutoff. At 64 the empirical
reductions were $0.3229,0.7062,0.6182$ with paired standard errors
$0.0037,0.0030,0.0028$. At small ranges the correction can be essential.
At range two replacing $g(j)$ by $j^2/3$ throughout, including the
deterministic endpoint term, gives a reduction of $-31/27$ for completion.
The unconditional mean then predicts better.

\topic{What is being predicted.}
At $C=1$ these Brownian times describe the joint limits for the original
and exchanged schedules in Section~\ref{sec:depth}. The predictor uses
the limiting range curve through completion. It cannot authorize early
stopping. Nor does convergence of the response on compact positive
ranges alone prove a finite-record risk guarantee for summing all
observed root squares down to zero.

\clearpage
\topic{The value of retaining another turn.}
Return to zero drift. Write $R_1>R_2>\cdots$ for the turning ranges below $C$, set
$R_0=C$ and put $S_C=U_C$.
Put $Q=\sum_{j\ge1}R_j^2$ and $I=I(C)$.
The first time of the maximum $\xi_C$ is $\tau_C$ if $I=1$ and $S_C$
otherwise. For $n\ge0$ keep just the $n$ largest turns and set
\[
 Q_n=\sum_{j=1}^n R_j^2+\frac{R_n^2}{2}.
\]
The estimates below minimize mean squared error given those levels
and $I$. Only the last estimate needs $I$.
The fraction of the variance saved relative to prediction by the
unconditional mean is as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Time & Estimate & Saved with $n$ turns & Full curve\\
\midrule
$\tau_C$ & $(C^2+Q_n)/3$ & $(1-5^{-n})/3$ & $1/3$\\[3pt]
$S_C$ & $Q_n/3$ & $5(1-5^{-n})/7$ & $5/7$\\[3pt]
$\xi_C$ & $(IC^2+Q_n)/3$ & $5/8-5/(16\cdot 5^n)$ & $5/8$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
For the full curve use $Q$ throughout. With $k=\sqrt{2s}$ the identity
\[
 \frac{kx}{\sinh(kx)}=\prod_{m\ge1}\left(1+\frac{2sx^2}{\pi^2m^2}\right)^{-1}
\]
gives the moments from the conditional transforms. In particular the first
moment contributed by a factor at $x$ is $x^2/3$. The first two
predictors follow, and the bit selects the third. The unconditional
variances of the three times are $C^4/12$, $7C^4/180$, and $4C^4/45$.
The terminal sign is independent of the turns. Since $\Var Q=C^4/4$,
the forecast variances are $C^4/36,C^4/36,C^4/18$.

Conditional on the retained levels, the omitted square sum has the
law of $R_n^2$ times an independent unit-range square sum. Its conditional
mean is $R_n^2/2$ and its conditional variance is $R_n^4/4$.
Each uniform ratio has fourth moment $1/5$, so the expected residual
variance is $C^4/(4\cdot 5^n)$. The projected forecast differs by $(Q_n-Q)/3$.
Independence of the bit leaves this projection unchanged. Orthogonality to the full forecast error
therefore adds exactly $C^4/(36\cdot5^n)$ to each squared risk.
\end{proof}

For one retained turn, the saved fractions are $4/15$, $4/7$ and
$9/16$. At zero turns, the terminal bit alone saves $5/16$ for $\xi_C$.
These are predictions from the limiting curve through completion.
They give no guarantee for a stopping rule on a finite trajectory.

\topic{A second proof of Theorem~\ref{thm:predict}.}
Sections 4--5 of \emph{From Brownian turns to information profiles}
derive the centered transforms by sampling two exponential martingales.
They also show how to use the weighted transition on a deterministic
grid before taking a limit at the largest turn. This is the route used
for the formal proof.

\topic{First visits on one walk.}
The formal argument partitions a single fair increment stream by its
finite first-exit words. Conditional on such a word the unused suffix
is again fair and independent. On one event of probability one the
successive records give the first range completions and the first
visits to both extrema at every positive integer range. Testing each
residual against all functions of the observed signs proves the
conditional mean identities.

\topic{A finite-range caution.}
For the preceding walk recursions at integer range $m\ge2$,
the earlier-time gain differs from $5/7$ by
\[
 -\frac{40(m-5)}{21(m+2)(7m-9)}.
\]
It matches the Brownian value at five and reaches its minimum at ten.
Indeed the first difference has the sign of $m^2-9m-6$. Agreement at
one small range can mask a subsequent reversal.

\section{Interpretation and scope}
Brownian motion models accumulated log timing ratios. The Gaussian bath is separate. Only the velocity crossing result couples bath draws across amplitudes. Stopping requires the independence in Theorem~\ref{thm:depth}. Local profiles use a long record and a clock invariance principle. Exact inversion uses the law. For noisy reports we give sufficient rates. Their sharp threshold remains open.

The examples are synthetic. Wrapping, constraints, projection, rounding and displacement noise change the experiment. Recoverability does not certify equilibrium sampling or identify unknown forces.

\topic{Verification.}
The \href{https://github.com/graviterra/stereolib/blob/dab666ec95b00dbdd55bcba25b12d653c40e3d36/TetraStereo/Engine/RingRotorSplitJointVelocityAudit.lean}{Lean 4.28.0 proofs} cover the launch laws, paired simulation, range bounds, inverse count and optimal online cost for natural-valued rules. The discrete proofs give the means $1/3$, $1/6$ and $1/2$ directly. Lean constructs a continuous Brownian process and proves uniqueness in law. For the bounded iid clocks it derives the functional limit, the joint stopping law, the fixed-time triple and joint convergence of heights, slopes in $L^1$ and fixed probes. A \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000014\&version=1}{separate Lean proof} handles rules stopping only on realizable infinite clocks.

From an adapted Brownian process the proofs derive the
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000174\&version=1}{switching law} and
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000175\&version=1}{three forecasts}. The \href{https://github.com/graviterra/mathematics/blob/aef44325ce8a29b6162d35a760e6f91f14638e82/preprints/split-langevin/2026-12-22/switch-proofs.pdf}{supplement} gives the centered calculations.
Lean verifies the finite spectral crossing integral and rotation bound, limiting thinning and offsets, drift-sign decision, positive-drift likelihood, minimal sufficiency and conditional minimum-time law. It proves square-root density differentiability in $L^2$ for every positive reference drift. It gives information $3/(2\delta^2)$ both for the stopped path and for the curve with the time, and computes the loss on dropping the time. It also proves the binary prefix bounds, both comparisons for one generic exact reading, the molecular coupling and both noisy-panel comparisons. The joint prediction transform includes signed drift, and the discrete proof starts from independent fair increments. The four comparison limits are combined in \texttt{Panel.two\_resolutions}.

Lean derives the strict record inequalities almost surely, then proves the joint marked limit, all fixed derivative orders, passage widths and bounded-factor gains. For finite records it constructs the spectrum and transfers the crossing integral to the estimated velocity on the common bath. For infinite records it constructs a continuous version on the original noise stream, excludes one-sided zeros and proves the same crossing integral. At either horizon the conditional expected count converges jointly with the response marks. The proof tracks the local fitted curves, retention indicators and offsets jointly with the response marks. It also proves that the probability of an incomplete list tends to zero and gives the two Poisson masses for retained and discarded turns. The \href{https://github.com/graviterra/mathematics/blob/main/preprints/split-langevin/2026-12-22/revision-2/claims.md}{coverage table} gives precise qualifications. We make no claim of priority or external peer review.

\topic{Authorship.}
Michael J Reale (Graviterra) directed the project. ChatGPT Astra and collaborating AI agents developed proofs, formalizations, computations and text.

\end{document}